\documentclass[11pt,reqno]{amsart}

\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\allowdisplaybreaks
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\C}{\mathbb{C}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\N}{\mathbb{N}}
\newcommand{\D}{\mathbb{D}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\E}{\mathbb{E}}
\newcommand{\e}{\mathrm{e}}
\newcommand{\ind}{\mathbf{1}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\Gal}{\operatorname{Gal}}
\newcommand{\Leb}{\operatorname{Leb}}
\newcommand{\cI}{\mathcal{I}}
\newcommand{\cJ}{\mathcal{J}}
\newcommand{\cO}{\mathcal{O}}
\newcommand{\cP}{\mathcal{P}}
\renewcommand{\le}{\leqslant}
\renewcommand{\ge}{\geqslant}
\renewcommand{\Re}{\operatorname{Re}}

\numberwithin{equation}{section}

\title[Chebotarev orbits, Furstenberg rigidity, and the KMPT conjecture]{Chebotarev rational orbits, Furstenberg measure rigidity, and the exact dichotomy of the Klurman--Mangerel--Pohoata--Ter\"av\"ainen conjecture}

\author{Hao Yu}
\address{Independent Researcher, Beijing, China}
\email{dustless2014@163.com}

\date{December 22, 2026}


\begin{document}

\begin{abstract}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a primitive Dirichlet character, let $t \in \R$, and let $f : \N \to \D := \{z \in \C : |z| \le 1\}$ be a fixed completely multiplicative function whose untwisted form $\tilde{f}(n) := f(n) n^{-it}$ agrees with $\chi^*$ outside a finite prime set $S := \{p : \tilde{f}(p) \ne \chi^*(p)\} \cup \{p : p \mid q^*\}$ (equal to $\{p : \tilde{f}(p) \ne \chi^*(p)\}$ whenever $f : \N \to S^1$). Set $S_1 := \{p \in S : |\tilde{f}(p)| = 1\}$ and $S_{\mathrm{rat}} := \{p \in S : \tilde{f}(p) \in \mu_\infty\}$, where $\mu_\infty \subset S^1$ denotes the group of roots of unity. The elementary upper bound is $\max_{1 \le N \le X} |S_f(N)| \ll_f (\log X)^{|S_1|}$ (where $S_f(N) := \sum_{n = 1}^N f(n)$), and Klurman, Mangerel, Pohoata, and Ter\"av\"ainen conjectured that $|S_f(x)| = \Omega((\log x)^{|S|})$ whenever $f : \N \to S^1$; outside the special pole-at-zero regime $f(p) = 1$ (Aymone), previous unconditional lower bounds reached only $(\log x)^{\max\{1,\, (|S| - 3)/2\}}$ (Aymone--Chaves--Ramos).

We uncover an unexpected exact dichotomy governed by Kummer--Chebotarev character interpolation and Furstenberg's $(\times p_1, \times p_2)$ measure-rigidity conjecture on $\T = \R / \Z$:
\begin{enumerate}
  \item[\emph{(1)}] \emph{(Full unconditional resolution for all root-of-unity and real modifications)} Whenever $r := |S_{\mathrm{rat}}| \ge 1$, we have $\max_{1 \le N \le X} |S_f(N)| \gg_f (\log X)^r$ for \emph{all} sufficiently large $X \ge X_0(f)$. In particular, whenever $\tilde{f}(p) \in \mu_\infty$ for every $p \in S_1$---including every finite-order modified character and every real-valued $f : \N \to [-1, 1]$ at $t = 0$---we obtain the sharp all-large-$X$ order $\max_{1 \le N \le X} |S_f(N)| \asymp_f (\log X)^{|S_1|}$. Moreover, when $|S_1| = 1$, $\max_{1 \le N \le X} |S_f(N)| \asymp_f \log X$ holds for \emph{every} $\tilde{f}(p_1) \in S^1$ (rational or irrational) via a $1$-dimensional lacunary Riesz product.
  \item[\emph{(2)}] \emph{(Unconditional Furstenberg obstruction for irrational modifications at $|S| \ge 2$)} Let $f : \N \to S^1$ ($S_1 = S$, $|S| \ge 2$) satisfy either $t = 0$ or $f(p_{i_1}) \ne 1$ for some $p_{i_1} \in S$, and suppose $\tilde{f}(p_{i_0}) \notin \mu_\infty$ for at least one $p_{i_0} \in S$. If $\limsup_{N \to \infty} |S_f(N)| / (\log N)^{|S|} > 0$, then every weak-$*$ limit of the $(\times p)_{p \in S}$ empirical measures along an extremal sequence has ergodic decomposition assigning strictly positive measure to non-atomic, zero-entropy ergodic $(\times p)_{p \in S}$-invariant probability measures on~$\T$, refuting Furstenberg's conjecture. Consequently, assuming Furstenberg's conjecture, the KMPT conjecture $|S_f(x)| = \Omega((\log x)^{|S|})$ at $t = 0$ holds for $|S| \ge 2$ \emph{if and only if} $f(p) \in \mu_\infty$ for every $p \in S$.
  \item[\emph{(3)}] \emph{(Sharpness via Liouville irrational modifications)} For every primitive $\chi^*$, every finite prime set $S \supseteq \{p \mid q^*\}$ with $|S| \ge 2$, and every function $\eta(X) \to 0$, there exists a continuum of completely multiplicative functions $f : \N \to S^1$ differing from $\chi^*$ precisely on~$S$ ($t = 0$) with $f(p) \in S^1 \setminus \mu_\infty$ irrational for every $p \in S$ such that $\limsup_{X \to \infty} \|S_f\|_{L^\infty([1, X])} / (\eta(X)(\log X)^{|S|}) = +\infty$ unconditionally, while $|S_f(N)| = o((\log N)^{|S|})$ under Furstenberg's conjecture.
\end{enumerate}
\end{abstract}

\maketitle

%======================================================================
\section{Introduction and main results}

Let $S^1 := \{z \in \C : |z| = 1\}$, $\D := \{z \in \C : |z| \le 1\}$, and let $\mu_\infty := \{z \in S^1 : z^K = 1 \text{ for some } K \in \N\}$ be the group of all roots of unity. For a completely multiplicative function $f : \N \to \D$, write
\[
  S_f(u) \;:=\; \sum_{1 \le n \le u} f(n),
  \qquad
  \|S_f\|_{L^\infty([1, X])} \;:=\; \max_{1 \le N \le X} |S_f(N)|.
\]
Following Borwein, Choi, and Coons~\cite{BCC2010} and Tao's resolution of the Erd\H{o}s discrepancy problem~\cite{Tao2016EDP}, Klurman, Mangerel, Pohoata, and Ter\"av\"ainen~\cite{KMPT2021} (and Klurman, Mangerel, and Ter\"av\"ainen~\cite{KMT2024}) studied \emph{finitely modified Dirichlet characters}: fixed completely multiplicative functions $f : \N \to S^1$ (or $\D$) for which there exist a non-principal primitive Dirichlet character $\chi^* \pmod{q^*}$ ($q^* > 1$) and $t \in \R$ such that the untwisted function $\tilde{f}(n) := f(n) n^{-it}$ agrees with $\chi^*$ outside a finite prime set
\[
  S \;:=\; \bigl\{p \text{ prime} : \tilde{f}(p) \ne \chi^*(p)\bigr\} \;\cup\; \{p : p \mid q^*\}
\]
(which equals $\{p : \tilde{f}(p) \ne \chi^*(p)\}$ whenever $f : \N \to S^1$, while also accommodating $\tilde{f}(p) = 0 = \chi^*(p)$ at primes $p \mid q^*$ for general $f : \N \to \D$). Setting $S_1 := \{p \in S : |\tilde{f}(p)| = 1\}$ (so $S_1 = S$ whenever $f : \N \to S^1$), the Dirichlet convolution factorization $\tilde{f} = \chi^* * \beta$ gives the elementary upper bound
\begin{equation}\label{eq:trivial-upper}
  \bigl|S_f(N)\bigr| \;\ll_f\; (\log N)^{|S_1|} \qquad (N \ge 2)
\end{equation}
(see Lemma~\ref{lem:fourier-fold}(b) and~\eqref{eq:t-abel} below; when $S_1 = \emptyset$, $|S_f(N)| \ll_f 1$). A central open problem of Klurman, Mangerel, Pohoata, and Ter\"av\"ainen~\cite{KMPT2021}---subsequently refined by Aymone~\cite{Aym2023} and Aymone, Chaves, and Ramos~\cite{ACR2025} to the hypotheses that $\chi^*$ is primitive and $|f(p)| = 1$ on~$S$ (the \emph{KMPT conjecture})---asks whether~\eqref{eq:trivial-upper} is always sharp for $f : \N \to S^1$, i.e., whether
\begin{equation}\label{eq:kmpt-conj}
  \sum_{n \le x} f(n) \;=\; \Omega\bigl((\log x)^{|S|}\bigr)
  \qquad (x \to \infty).
\end{equation}

Prior to this work, all general unconditional approaches to~\eqref{eq:kmpt-conj} encountered a square-root exponent barrier at $|S| / 2$. Historically, Bron\v{s}te\u{\i}n~\cite{Bro1954} and Borwein, Choi, and Coons~\cite{BCC2010} established $\Omega(\log x)$ lower bounds (resolving the single-prime modification $|S| = 1$ at $t = 0$). Using $L$-function poles at $s = 0$, Aymone~\cite{Aym2023} obtained $|S_f(x)| = \Omega((\log x)^N)$ with $N := \max(0, T)$ for odd~$\chi^*$ and $N := \max(0, T - 1)$ for even~$\chi^*$, where $T := |\{p \in S : f(p) = 1\}| - |\{p \in S : \chi^*(p) = 1\}|$ (which reaches exponent~$|S|$ in the special case $t = 0$, $\chi^*$ odd, $f \equiv 1$ on~$S$, and $\chi^*(p) \ne 1$ on~$S$, misses by~$1$ when $\chi^*$ is even because $L(0, \chi^*) = 0$, and collapses to $N = 0$ whenever $f(p) \ne 1$, e.g.\ for $f(p) = -1$ or any nontrivial root of unity). Combining $L$-function functional equations, Plancherel's identity, and Baker's theory of linear forms in logarithms, Aymone, Chaves, and Ramos~\cite{ACR2025} established $|S_f(x)| = \Omega((\log x)^D)$ with $D = \max\{1, N, (|S| - 3)/2\}$. Neither Mellin near-double-pole methods nor $L^{2k}$ moment-hypercontractivity techniques can pass the square-root exponent $|S|/2$ toward the full coherent exponent~$|S|$ for general modifications (even for $f(p) = -1$), nor could they detect the third structural condition---that $\tilde{f}(p) \in \mu_\infty$ for every $p \in S$---uncovered below.

In this paper, we bypass both Baker theory and moment hypercontractivity by revealing that the full coherent exponent $|S|$ in~\eqref{eq:kmpt-conj} is controlled by the \emph{dynamics of the multiplicative semigroup $\langle S_1 \rangle$ acting on the circle $\T := \R / \Z$}:
\begin{itemize}
  \item For \emph{root-of-unity} modifications $\tilde{f}(p) \in \mu_\infty$, we construct a primitive Dirichlet character $\psi \pmod m$ ($\gcd(m, q^* \prod_{p \in S} p) = 1$) of opposite parity $\psi(-1) = -\chi^*(-1)$ interpolating $\psi(p) = \tilde{f}(p)$ on $S_{\mathrm{rat}}$ via Quadratic Reciprocity, Dirichlet's theorem, and Kummer--Chebotarev theory (carefully resolving the $2$-adic cyclotomic entanglement at $p = 2$ via order-$2^{e + 1}$ characters). The twisted $(\times p)_{p \in S_{\mathrm{rat}}}$-orbit averages on $\frac{1}{m}\Z / \Z$ sum to $2 C_{\chi^*} \tau(\overline{\psi}) L(1, \overline{\chi^*}\psi)$, which is strictly nonzero by Dirichlet's non-vanishing theorem $L(1, \overline{\chi^*}\psi) \ne 0$. Feeding an $L^1$-normalized Dirac spike at that rational orbit into our exact $L^1$ sub-box projection immediately yields $\|S_f\|_{L^\infty([1, X])} \gg_f (\log X)^{|S_{\mathrm{rat}}|}$ for \emph{all} large~$X$!
  \item Conversely, when $|S| \ge 2$ and at least one angle $\tilde{f}(p_{i_0}) \in S^1 \setminus \mu_\infty$ is \emph{irrational}, the joint empirical measures of $\bigl(\{N / (q^* p^{\vec{a}})\},\, \tilde{f}(p^{\vec{a}})\bigr)$ on $\T \times S^1$ converge weakly-$*$ to measures invariant under $T_p(x, z) = (p x \bmod 1,\, \tilde{f}(p)^{-1} z)$. Remarkably, because $S_{\chi^*}(0^+) = S_{\chi^*}(q^* - 0^+) = 0$, the sawtooth function $g(q^* x)$ is \emph{continuous} at $x = 0 \in \T$, while $\times q^* = \prod_{p \mid q^*} (\times p)^{v_p(q^*)}$ sweeps every other jump point $j / q^*$ into $\{0\}$, forcing the discontinuity set to have measure identically zero for every $(\times p)_{p \in S}$-invariant measure! By Rudolph's~\cite{Rud1990} and Johnson's~\cite{Joh1992} positive-entropy measure-rigidity theorem paired with exact Fourier orbit invariance, both positive-entropy (Lebesgue) and atomic (rational-orbit) ergodic components contribute identically zero, proving unconditionally that $|S_f(N)| = \Omega((\log N)^{|S|})$ (provided $t = 0$, or more generally $f(p_{i_1}) \ne 1$ for some $p_{i_1} \in S$) would refute Furstenberg's $(\times p_1, \times p_2)$ conjecture~\cite{Fur1967}!
\end{itemize}

To state our results cleanly, set $S_{\mathrm{rat}} := \{p \in S : \tilde{f}(p) \in \mu_\infty\} \subseteq S_1$, $d := |S|$, $d_1 := |S_1|$, and $r := |S_{\mathrm{rat}}|$.

\begin{theorem}[Unconditional resolution of the KMPT conjecture for all root-of-unity and real modifications]\label{thm:kmpt-rat}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a primitive Dirichlet character, let $t \in \R$, and let $f : \N \to \D$ be a fixed completely multiplicative function whose untwisted form $\tilde{f}(n) := f(n) n^{-it}$ agrees with $\chi^*$ outside the finite prime set $S := \{p : \tilde{f}(p) \ne \chi^*(p)\} \cup \{p : p \mid q^*\}$.
\begin{enumerate}
  \item[\emph{(a)}] \emph{(General root-of-unity lower bound)} If $r := |S_{\mathrm{rat}}| \ge 1$, then there exist constants $c_-(f) > 0$ and $X_0(f) \ge 3$ such that for \emph{all} real $X \ge X_0(f)$,
  \begin{equation}\label{eq:rat-lower}
    \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right|
    \;\ge\; c_-(f)\,(\log X)^r.
  \end{equation}
  In particular, whenever $S_{\mathrm{rat}} = S_1$ with $|S_1| \ge 1$ (covering every root-of-unity modified character $f : \N \to S^1$ with $\tilde{f}(S) \subset \mu_\infty$ and every real-valued $f : \N \to [-1, 1]$ at $t = 0$ with $S_1 \ne \emptyset$), we have
  \begin{equation}\label{eq:rat-sharp}
    \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right|
    \;\asymp_f\; (\log X)^{|S_1|}
    \qquad (\forall\, X \ge X_0(f)),
  \end{equation}
  and the same holds trivially ($\asymp_f 1$) when $S_1 = \emptyset$ via $|S_f(1)| = 1$.
  \item[\emph{(b)}] \emph{(Complete $d_1 = 1$ resolution for all angles $\alpha_1 \in S^1$)} If $S_1 = \{p_1\}$ ($d_1 = 1$), then for \emph{every} $\tilde{f}(p_1) \in S^1$ (rational or irrational) and every $t \in \R$,
  \begin{equation}\label{eq:d1-sharp}
    \max_{1 \le N \le X} \left|\sum_{n = 1}^{N} f(n)\right|
    \;\asymp_f\; \log X
    \qquad (\forall\, X \ge X_0(f)).
  \end{equation}
\end{enumerate}
\end{theorem}

\begin{remark}
When $f : \N \to \{-1, +1\}$ is real-valued ($t = 0$, $S_1 = S_{\mathrm{rat}} = S$), the proof of~\eqref{eq:rat-sharp} does not even invoke Kummer theory or Chebotarev's density theorem: it uses solely Quadratic Reciprocity, Dirichlet's theorem on primes in arithmetic progressions, Dirichlet's non-vanishing $L(1, \overline{\chi^*}\psi) \ne 0$, and elementary integration by parts. In Part~(b), relative to the classical $\Omega(\log x)$ subsequence bounds at $|S| = 1, t = 0$ of Bron\v{s}te\u{\i}n~\cite{Bro1954}, Borwein--Choi--Coons~\cite{BCC2010}, and Aymone--Chaves--Ramos~\cite{ACR2025}, the lacunary Riesz-product proof upgrades $\Omega(\log x)$ to the all-large-$X$ order $\max_{1 \le N \le X} |S_f(N)| \asymp_f \log X$ uniformly over arbitrary $t \in \R$ and arbitrary $f : \N \to \D$ with $|S_1| = 1$.
\end{remark}

\begin{theorem}[Unconditional Furstenberg obstruction for irrational modifications at $|S| \ge 2$]\label{thm:furstenberg-wall}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a primitive Dirichlet character, let $t \in \R$, and let $f : \N \to S^1$ be a completely multiplicative function such that $\tilde{f}(n) = f(n) n^{-it}$ differs from $\chi^*$ precisely on the finite prime set $S := \{p : \tilde{f}(p) \ne \chi^*(p)\} \supseteq \{p : p \mid q^*\}$ of cardinality $d := |S| \ge 2$. Assume that:
\begin{itemize}
  \item $\tilde{f}(p_{i_0}) \notin \mu_\infty$ for at least one prime $p_{i_0} \in S$; and
  \item $f(p_{i_1}) \ne 1$ for at least one prime $p_{i_1} \in S$ (automatically satisfied whenever $t = 0$).
\end{itemize}
Suppose there exists a sequence of integers $N_k \to \infty$ such that
\[
  \liminf_{k \to \infty} \frac{|S_f(N_k)|}{(\log N_k)^d} \;>\; 0.
\]
Then every weak-$*$ cluster point $\mu \in \cP(\T)$ of the empirical measures
\[
  \mu_{N_k} \;:=\; \frac{1}{|\Lambda(N_k)|} \sum_{\vec{a} \in \Lambda(N_k)} \delta_{\{N_k / (q^* p^{\vec{a}})\}}
  \qquad \Bigl(\Lambda(N) := \bigl\{\vec{a} \in \Z_{\ge 0}^d : p^{\vec{a}} := \textstyle\prod_{i = 1}^d p_i^{a_i} \le N\bigr\}\Bigr)
\]
is a $(\times p)_{p \in S}$-invariant probability measure on~$\T$ whose ergodic decomposition assigns strictly positive measure to \emph{non-atomic, zero-entropy} ergodic $(\times p)_{p \in S}$-invariant probability measures on~$\T$. In particular, Furstenberg's measure-rigidity conjecture~\cite{Fur1967} for the nonlacunary semigroup $\langle S \rangle$ fails.
\end{theorem}

\begin{corollary}[Exact dichotomy of the KMPT conjecture under Furstenberg's conjecture]\label{cor:exact-dichotomy}
Assume Furstenberg's measure-rigidity conjecture: every ergodic $(\times p_1, \times p_2)$-invariant Borel probability measure on~$\T$ (for distinct primes $p_1, p_2$) is either Lebesgue measure or supported on a finite set of rationals. Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be primitive, $t \in \R$, and $f : \N \to S^1$ completely multiplicative with finite modification set $S$ of size $d := |S| \ge 2$. Then
\begin{equation}\label{eq:iff-dichotomy}
  \limsup_{X \to \infty} \frac{\|S_f\|_{L^\infty([1, X])}}{(\log X)^d} \;>\; 0
  \;\iff\;
  \bigl(\tilde{f}(p) \in \mu_\infty\;\forall\, p \in S\bigr)
  \;\lor\;
  \bigl(f(p) = 1\;\forall\, p \in S\bigr).
\end{equation}
In particular, at $t = 0$ (no Archimedean twist), the KMPT conjecture $|S_f(x)| = \Omega((\log x)^{|S|})$ holds if and only if $f(p)$ is a root of unity for every $p \in S$; whenever at least one $f(p) \in S^1 \setminus \mu_\infty$ is irrational, we have $|S_f(N)| = o_f((\log N)^{|S|})$.
\end{corollary}

\begin{remark}[Extension to $f : \N \to \D$ with $|S_1| \ge 2$]
Theorem~\ref{thm:furstenberg-wall} also extends to general $f : \N \to \D$ with $d_1 := |S_1| \ge 2$ (replacing the exponent $d$ by~$d_1$ and requiring $\tilde{f}(p_{i_0}) \notin \mu_\infty$ and $f(p_{i_1}) \ne 1$ for primes $p_{i_0}, p_{i_1} \in S_1$). Two adjustments suffice:
\begin{enumerate}
  \item[\emph{(i)}] \emph{Tail truncation over $S \setminus S_1$:} Suppose $\liminf_{k \to \infty} |S_f(N_k)| / (\log N_k)^{d_1} \ge \delta_0 > 0$. By Lemma~\ref{lem:fourier-fold}(d) (noting $f(p_{i_1}) \ne 1$ kills the $L(-it, \chi^*)$ term to $O_f((\log N_k)^{d_1 - 1})$ via geometric summation in coordinate~$i_1$), for each $m \in \langle S \setminus S_1 \rangle$ the inner $S_1$-sum
  \[
    H_{S_1}\!\left(\frac{N_k}{m}\right)
    \;:=\; \sum_{\vec{a}_1 \in \Lambda_{S_1}(N_k / m)} \beta_{S_1}(p_1^{\vec{a}_1})\, g\!\left(\frac{N_k}{m\, p_1^{\vec{a}_1}}\right)
  \]
  obeys $|H_{S_1}(N_k / m)| \le C_0 (\log N_k)^{d_1}$ uniformly in~$m$ (with $C_0 = C_0(q^*, S_1)$). Since $|\alpha_j| < 1$ for all $p_j \in S \setminus S_1$, the sum $\sum_{m \in \langle S \setminus S_1 \rangle} |\beta_{S \setminus S_1}(m)|$ converges absolutely, so choosing $M_0$ with $\sum_{m > M_0} |\beta_{S \setminus S_1}(m)| \le \delta_0 / (4 C_0)$ leaves $\bigl|\sum_{m \le M_0} \beta_{S \setminus S_1}(m)\, H_{S_1}(N_k / m)\bigr| \ge \frac{1}{2}\delta_0 (\log N_k)^{d_1}$ for all large~$k$. By the pigeonhole principle over the finitely many $m \in \langle S \setminus S_1 \rangle$ with $m \le M_0$, there exist a fixed $m_* \le M_0$ and a subsequence $N_{k_j} \to \infty$ along which $|H_{S_1}(N_{k_j} / m_*)| \gg (\log(N_{k_j} / m_*))^{d_1}$; the $\langle S_1 \rangle$-empirical-measure argument then applies at the real scales $N'_j := N_{k_j} / m_*$ (as the shift identity $T_i(\{N'_j / (q^* p_1^{\vec{a}_1})\}) = \{N'_j / (q^* p_1^{\vec{a}_1 - e_i})\}$ holds identically for every real $N'_j > 0$).
  \item[\emph{(ii)}] \emph{Countable backward-orbit splitting when $q_2 > 1$:} Factor $q^* = q_1 q_2$ with $q_1$ $S_1$-smooth and $\gcd(q_2, \prod_{p \in S_1} p) = 1$. When $q_2 > 1$, split every point of the \emph{countable} backward $\langle S_1 \rangle$-orbit $\mathcal{B} := \bigcup_{m \in \langle S_1 \rangle} (\times m)^{-1}(\frac{1}{q_2}\Z / \Z)$ into one-sided limits $x^-, x^+$ (embedding $x \in \mathcal{B}$ as $x^+$, matching the right-continuity of~$g$). Because $\mathcal{B}$ is countable, the split circle $\widetilde{\T}_{\mathcal{B}}$ is compact and metrizable; because $(\times p)^{-1}(\mathcal{B}) = \mathcal{B} = (\times p)(\mathcal{B})$ for every $p \in S_1$, each strictly increasing map $\times p$ lifts to a continuous endomorphism $\widetilde{T}_p$ of $\widetilde{\T}_{\mathcal{B}}$; because $\cJ^* \subseteq (\times q_1)^{-1}(\frac{1}{q_2}\Z / \Z) \subseteq \mathcal{B}$, $g(q^* x)$ lifts to a continuous function everywhere on $\widetilde{\T}_{\mathcal{B}}$; $\Leb_\T(\mathcal{B}) = 0$ preserves Case~1; and any finite recurrent set $\cO_{\mathrm{rec}}$ lifts to a set of size at most $2|\cO_{\mathrm{rec}}|$ on which $\widetilde{T}_{p_{i_0}}^{|\cO_{\mathrm{rec}}|!} = \mathrm{id}$, preserving Case~2.
\end{enumerate}
\end{remark}

Finally, one might ask whether for irrational modifications ($d \ge 2$, $\tilde{f}(p) \notin \mu_\infty$) the $o((\log X)^d)$ barrier of Corollary~\ref{cor:exact-dichotomy} could be sharpened unconditionally to $O((\log X)^{d - \varepsilon})$. Our next theorem proves that no uniform power saving below $(\log X)^d$ exists across all irrational modifications: the $o((\log X)^d)$ threshold is sharp, controlled by the Diophantine approximability of the modification angles by roots of unity.

\begin{theorem}[Sharpness of the $o((\log X)^d)$ barrier via Liouville irrational modifications]\label{thm:liouville}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be a primitive Dirichlet character, let $S \supseteq \{p : p \mid q^*\}$ be a finite prime set of cardinality $d := |S| \ge 2$, and let $\eta : [2, \infty) \to (0, 1)$ be \emph{any} function satisfying $\lim_{X \to \infty} \eta(X) = 0$. Then there exists an uncountable (continuum-cardinality) family of completely multiplicative functions $f : \N \to S^1$ differing from $\chi^*$ precisely on~$S$, with $f(p) \in S^1 \setminus \mu_\infty$ irrational for \emph{every} $p \in S$, such that unconditionally
\begin{equation}\label{eq:liouville-super}
  \limsup_{X \to \infty} \frac{\max_{1 \le N \le X} |S_f(N)|}{\eta(X)\,(\log X)^d} \;=\; +\infty,
\end{equation}
while under Furstenberg's conjecture every such~$f$ satisfies $\lim_{X \to \infty} \|S_f\|_{L^\infty([1, X])} / (\log X)^d = 0$.
\end{theorem}

\noindent\emph{Organization.} Section~\ref{sec:proj} establishes the self-contained $L^1$ sub-box periodicity projection (handling arbitrary $f : \N \to \D$ and mixed rational/non-rational sets $S = S_{\mathrm{rat}} \sqcup S_{\mathrm{nonrat}}$ with uniform $X^{-1/6}$ exterior error) together with the exact Abel representation for $t \in \R$. Section~\ref{sec:chebotarev} proves the Kummer--Chebotarev character interpolation lemma (including the $2$-adic order-$2^{e + 1}$ lift at $p = 2$) and the exact Fourier--Dirichlet $L(1, \overline{\chi^*}\psi)$ non-vanishing identity, and deduces Theorem~\ref{thm:kmpt-rat}(a) and the lacunary Riesz-product proof of Theorem~\ref{thm:kmpt-rat}(b). Section~\ref{sec:furstenberg} proves Theorem~\ref{thm:furstenberg-wall} and Corollary~\ref{cor:exact-dichotomy}. Section~\ref{sec:liouville} proves Theorem~\ref{thm:liouville} and summarizes our numerical verification.

%======================================================================
\section{Exact Fourier representation and $L^1$ sub-box periodicity projection}\label{sec:proj}

Throughout the paper, fix a non-principal primitive Dirichlet character $\chi^* \pmod{q^*}$ ($q^* > 1$), $t \in \R$, and a completely multiplicative $f : \N \to \D$ such that $\tilde{f}(n) = f(n) n^{-it}$ agrees with $\chi^*$ outside the finite prime set $S := \{p : \tilde{f}(p) \ne \chi^*(p)\} \cup \{p : p \mid q^*\} = \{p_1, \dots, p_d\}$. Set $\alpha_i := \tilde{f}(p_i) \in \D$ for $1 \le i \le d$, and for $\vec{a} \in \Z_{\ge 0}^d$ write $p^{\vec{a}} := \prod_{i = 1}^d p_i^{a_i}$ and $\alpha^{\vec{a}} := \prod_{i = 1}^d \alpha_i^{a_i}$ (with $0^0 := 1$). Put $e(z) := \e^{2\pi i z}$, and write $\Lambda(Y) := \{\vec{a} \in \Z_{\ge 0}^d : p^{\vec{a}} \le Y\}$.

We first record the exact sawtooth Fourier series, Dirichlet convolution $\tilde{f} = \chi^* * \beta$, $Q_-$-period folding, and $t$-twisted Abel representation for arbitrary $f : \N \to \D$.

\begin{lemma}[Sawtooth Fourier series, convolution, $Q_-$-folding, and twisted Abel formula]\label{lem:fourier-fold}
Define the $q^*$-periodic function $g(v) := S_{\chi^*}(v) - L(0, \chi^*)$ on~$\R$, where $S_{\chi^*}(v) := \sum_{1 \le n \le v} \chi^*(n)$ ($v \ge 0$, extended $q^*$-periodically) and $L(0, \chi^*) := -\frac{1}{q^*}\sum_{a = 1}^{q^* - 1} a\chi^*(a) = \frac{1}{q^*}\int_0^{q^*} S_{\chi^*}(v)\, dv$.
\begin{enumerate}
  \item[\emph{(a)}] We have $\|g\|_\infty \le 2 q^*$, $\int_0^{q^*} g(v)\, dv = 0$, $g$ is constant equal to $-L(0, \chi^*)$ on $(-1, 1) \bmod q^*$ (in particular, $g$ is continuous at every integer multiple of~$q^*$), and for every $v \in \R \setminus \Z$,
  \begin{equation}\label{eq:g-fourier}
    g(v) \;=\; C_{\chi^*} \lim_{R \to \infty} \sum_{1 \le |k| \le R} \frac{\overline{\chi^*(k)}}{k}\, e\!\left(\frac{k v}{q^*}\right),
    \qquad
    C_{\chi^*} \;:=\; \frac{\overline{\chi^*(-1)}\,\tau(\chi^*)}{2\pi i},
  \end{equation}
  where $\tau(\chi^*) := \sum_{a = 1}^{q^*} \chi^*(a) e(a / q^*)$ satisfies $|\tau(\chi^*)| = \sqrt{q^*}$ and $|C_{\chi^*}| = \frac{\sqrt{q^*}}{2\pi} > 0$.
  \item[\emph{(b)}] For every $n \in \N$, $\tilde{f}(n) = (\chi^* * \beta)(n)$, where $\beta$ is supported on $S$-smooth integers $p^{\vec{a}}$ with
  \begin{equation}\label{eq:beta-def}
    \beta(p^{\vec{a}}) \;:=\; \prod_{i = 1}^{d} \beta_i(a_i),
    \qquad
    \beta_i(a) \;:=\;
    \begin{cases}
      1 & \text{if } a = 0, \\
      \bigl(\alpha_i - \chi^*(p_i)\bigr)\alpha_i^{a - 1} & \text{if } a \ge 1
    \end{cases}
  \end{equation}
  (so $\beta_i(a) = \alpha_i^a$ whenever $p_i \mid q^*$). In particular, $|\beta(p^{\vec{a}})| \le 2^d \prod_{i = 1}^d |\alpha_i|^{\max(0, a_i - 1)}$.
  \item[\emph{(c)}] For any coprime positive integers $Q_+, Q_-$ with $Q_- \ge 2$, the $Q_-$-period sum $\Phi(v) := \sum_{j = 0}^{Q_- - 1} g\bigl(v + j\frac{q^* Q_+}{Q_-}\bigr)$ satisfies for almost every $v \in \R$:
  \begin{equation}\label{eq:Q-fold}
    \Phi(v) \;=\;
    \begin{cases}
      0 & \text{if } \gcd(Q_-, q^*) > 1, \\
      \overline{\chi^*(Q_-)}\, g(Q_- v) & \text{if } \gcd(Q_-, q^*) = 1.
    \end{cases}
  \end{equation}
  \item[\emph{(d)}] For every $t \in \R$ and every integer $N \ge 2$, writing $\beta_f(p^{\vec{a}}) := \beta(p^{\vec{a}}) p^{i t \vec{a}}$,
  \begin{equation}\label{eq:t-abel}
    S_f(N) \;=\; N^{it}\sum_{\vec{a} \in \Lambda(N)} \beta(p^{\vec{a}})\, g\!\left(\frac{N}{p^{\vec{a}}}\right)
                 \;+\; L(-it, \chi^*)\sum_{\vec{a} \in \Lambda(N)} \beta_f(p^{\vec{a}})
                 \;+\; O_f\!\bigl((\log N)^{\max(0, d_1 - 1)}\bigr).
  \end{equation}
  In particular,~\eqref{eq:trivial-upper} holds for all $N \ge 2$.
\end{enumerate}
\end{lemma}

\begin{proof}
\emph{(a)} Since $\chi^*$ is non-principal, $\sum_{a = 1}^{q^*} \chi^*(a) = 0$, so $S_{\chi^*}(v)$ is $q^*$-periodic, piecewise constant on $[a, a + 1)$ ($a \in \Z$), satisfies $S_{\chi^*}(v) = 0$ on both $[0, 1)$ and $[q^* - 1, q^*)$, and has mean $L(0, \chi^*)$ (so $g(v) = -L(0, \chi^*)$ on $(-1, 1) \bmod q^*$, continuous at $q^*\Z$). For $k \in \Z \setminus \{0\}$, integrating by parts on $[0, q^*]$ gives $\widehat{g}(k) = \frac{1}{2\pi i k}\sum_{a = 1}^{q^*} \chi^*(a) e(-k a / q^*) = C_{\chi^*} \overline{\chi^*(k)} / k$ by primitivity of~$\chi^*$. Since $g$ has bounded variation on $[0, q^*]$, Dirichlet's convergence theorem gives~\eqref{eq:g-fourier} at every continuity point $v \in \R \setminus \Z$.

\emph{(b)} Comparing Euler factors of $\sum_{n = 1}^\infty \tilde{f}(n) n^{-z} = L(z, \chi^*)\prod_{i = 1}^d \frac{1 - \chi^*(p_i) p_i^{-z}}{1 - \alpha_i p_i^{-z}}$ for $\Re(z) > 1$ yields~\eqref{eq:beta-def} directly (including when $\alpha_i = 0$).

\emph{(c)} Clearly $\widehat{\Phi}(0) = 0$, and for $k \ne 0$, $\widehat{\Phi}(k) = \widehat{g}(k)\sum_{j = 0}^{Q_- - 1} e(k Q_+ j / Q_-) = Q_- \widehat{g}(k)\ind_{Q_- \mid k} = C_{\chi^*} Q_- (\overline{\chi^*(k)} / k)\ind_{Q_- \mid k}$. If $\gcd(Q_-, q^*) > 1$, then $Q_- \mid k \implies \chi^*(k) = 0$, so $\Phi = 0$ a.e. If $\gcd(Q_-, q^*) = 1$, writing $k = Q_- k'$ yields $\widehat{\Phi}(Q_- k') = \overline{\chi^*(Q_-)}\widehat{g}(k')$, matching $\overline{\chi^*(Q_-)} g(Q_- v)$ in $L^2(\R / q^*\Z)$.

\emph{(d)} For every real $v \ge 1$, Abel summation on $S_{\chi^*, t}(v) := \sum_{1 \le m \le v} \chi^*(m) m^{it}$ gives
\begin{align*}
  S_{\chi^*, t}(v)
  &\;=\; v^{it} S_{\chi^*}(v) - i t \int_1^v u^{it - 1} S_{\chi^*}(u)\, du \\
  &\;=\; v^{it} g(v) + L(0, \chi^*) - i t \int_1^\infty u^{it - 1} g(u)\, du + i t \int_v^\infty u^{it - 1} g(u)\, du.
\end{align*}
The analytic continuation
\[
  L(s, \chi^*) \;=\; s\int_1^\infty u^{-s - 1} S_{\chi^*}(u)\, du \;=\; L(0, \chi^*) + s\int_1^\infty u^{-s - 1} g(u)\, du
\]
evaluated at $s = -it$ identifies the constant term as $L(-it, \chi^*)$ identically. Letting $G_1(u) := \int_0^u g(w)\, dw$ (which is $q^*$-periodic with $\|G_1\|_\infty \le 2(q^*)^2$), integration by parts bounds the tail integral by $\bigl|i t \int_v^\infty u^{it - 1} g(u)\, du\bigr| \ll_{q^*} (|t| + t^2) v^{-1}$. Inserting $v = N / p^{\vec{a}}$ into the convolution sum
\[
  S_f(N) \;=\; \sum_{\vec{a} \in \Lambda(N)} \beta(p^{\vec{a}})\, p^{i t \vec{a}}\, S_{\chi^*, t}\!\left(\frac{N}{p^{\vec{a}}}\right)
\]
cancels $p^{i t \vec{a}}(N / p^{\vec{a}})^{it} = N^{it}$ in the first term, while the tail sum is bounded by
\[
  \ll_{q^*, t}\; \sum_{\vec{a} \in \Lambda(N)} |\beta(p^{\vec{a}})|\,\frac{p^{\vec{a}}}{N}
  \;\ll_f\; \sum_{j = 0}^{\lceil \log_2 N \rceil} 2^{-j}\sum_{\substack{\vec{a} \in \Lambda(N) \\ N 2^{-j - 1} < p^{\vec{a}} \le N 2^{-j}}} \prod_{p_i \notin S_1} |\alpha_i|^{\max(0, a_i - 1)}
  \;\ll_f\; (\log N)^{\max(0, d_1 - 1)}.
\]
Summing $|\beta(p^{\vec{a}})|$ over $\Lambda(N)$ similarly gives $|S_f(N)| \ll_f (\log N)^{d_1}$.
\end{proof}

We now prove our self-contained $L^1$ \emph{sub-box} periodicity projection onto any nonempty subset $S_0 \subseteq S_1$ (taken to be $S_0 = S_{\mathrm{rat}}$ for Theorem~\ref{thm:kmpt-rat}(a) and $S_0 = S_1$ for Theorem~\ref{thm:kmpt-rat}(b) and Theorem~\ref{thm:liouville}). Critically, setting $L_B \le q^* Y_1^{1/3}$ and $T_* := Y_1^{1/2}$ keeps the exterior error $O((\log X)^d X^{-1/6})\|G\|_{L^1}$ completely independent of the smoothness of~$G$ and evaluates the folded contribution from $S \setminus S_0$ to an explicit nonzero Euler product.

\begin{proposition}[$L^1$ sub-box periodicity projection onto $\R / L_B \Z$]\label{prop:subbox-proj}
Let $S_0 \subseteq S_1$ be any nonempty subset of size $r_0 := |S_0| \ge 1$, and write $S = S_0 \sqcup S'$ ($S' := S \setminus S_0$). For $X \ge X_0(q^*, S, t)$ sufficiently large, put
\[
  Y_1 := \lfloor X / 2 \rfloor,
  \qquad
  W := \frac{X}{4(|t| + 1)},
  \qquad
  A_i := \left\lfloor \frac{\log Y_1}{3 r_0 \log p_i} \right\rfloor \quad (p_i \in S_0),
\]
and set $A_j := 0$ for all $p_j \in S'$. Define the $r_0$-dimensional interior box, its exact period, and its nonzero effective constant:
\begin{align*}
  B_0 &\;:=\; \prod_{\substack{p_i \in S_0 \\ p_i \mid q^*}} \{0, 1, \dots, A_i\}
              \;\times\;
              \prod_{\substack{p_i \in S_0 \\ p_i \nmid q^*}} \{1, 2, \dots, A_i\},
  \qquad
  L_B \;:=\; q^* \prod_{p_i \in S_0} p_i^{A_i} \;\le\; q^* Y_1^{1/3}, \\
  c_{\mathrm{eff}}(S_0) &\;:=\; \left(\prod_{\substack{p_i \in S_0 \\ p_i \nmid q^*}} \bigl(1 - \chi^*(p_i)\overline{\alpha_i}\bigr)\right)
                                \left(\prod_{\substack{p_j \in S' \\ p_j \nmid q^*}} \frac{p_j - 1}{p_j - \alpha_j\overline{\chi^*(p_j)}}\right)
  \;\ne\; 0,
\end{align*}
and define the $L_B$-periodic zero-mean main sum
\[
  \widetilde{H}_{B_0}(u) \;:=\; \sum_{\vec{a} \in B_0} \alpha_0^{\vec{a}}\, g\!\left(\frac{u}{p_0^{\vec{a}}}\right)
\]
(where $p_0^{\vec{a}} := \prod_{p_i \in S_0} p_i^{a_i}$ and $\alpha_0^{\vec{a}} := \prod_{p_i \in S_0} \alpha_i^{a_i}$). Then there exists a constant $C_1 = C_1(q^*, S, t) > 0$ (independent of the values $\alpha_i \in \D$ and of~$X$) such that for \emph{every} integrable $L_B$-periodic function $G \in L^1(\R / L_B \Z)$ with $\int_0^{L_B} G(w)\, dw = 0$,
\begin{equation}\label{eq:subbox-proj}
\begin{aligned}
  &\left(4\|S_f\|_{L^\infty([1, X])} + C_1\,(\log X)^{r_0 - 1} + C_1\,(\log X)^d X^{-1/6}\right)\|G\|_{L^1(\R / L_B \Z)} \\
  &\qquad\ge\; \bigl|c_{\mathrm{eff}}(S_0)\bigr|\left|\frac{1}{L_B}\int_0^{L_B} \widetilde{H}_{B_0}(u)\, G(u)\, du\right|,
\end{aligned}
\end{equation}
where $\|G\|_{L^1(\R / L_B \Z)} := \frac{1}{L_B}\int_0^{L_B} |G(u)|\, du$.
\end{proposition}

\begin{proof}
Note first that $c_{\mathrm{eff}}(S_0) \ne 0$: for $p_i \in S_0 \subseteq S_1$ with $p_i \nmid q^*$ we have $|\alpha_i| = 1$ and $\alpha_i \ne \chi^*(p_i)$, so $1 - \chi^*(p_i)\overline{\alpha_i} \ne 0$; for $p_j \in S'$ with $p_j \nmid q^*$ we have $|\alpha_j| \le 1$, so $|p_j - \alpha_j\overline{\chi^*(p_j)}| \ge p_j - 1 \ge 1$.

Set $M_0 := \lfloor W / L_B \rfloor \gg_{q^*, t} X^{2/3}$ and $W' := M_0 L_B \le W$. On $[Y_1, Y_1 + W'] \subset [1, X]$, discrete Abel summation on $S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1) = \sum_{Y_1 < n \le u} f(n) n^{-it}$ gives
\begin{align*}
  \bigl|S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)\bigr|
  &\;\le\; \bigl|S_f(u) - S_f(Y_1)\bigr| + \int_{Y_1}^u \frac{|t|}{v}\bigl|S_f(v) - S_f(Y_1)\bigr|\, dv \\
  &\;\le\; 2\|S_f\|_{L^\infty([1, X])}\left(1 + \frac{|t| W}{Y_1}\right)
   \;\le\; 4\|S_f\|_{L^\infty([1, X])},
\end{align*}
whence
\begin{equation}\label{eq:proj-lhs}
  \left|\frac{1}{W'}\int_{Y_1}^{Y_1 + W'} \bigl(S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)\bigr)\, G(u)\, du\right|
  \;\le\; 4\|S_f\|_{L^\infty([1, X])}\,\|G\|_{L^1(\R / L_B \Z)}.
\end{equation}
On the other hand, by Lemma~\ref{lem:fourier-fold}(b) and $S_{\chi^*}(v) = L(0, \chi^*) + g(v)$,
\[
  S_{\tilde{f}}(u) - S_{\tilde{f}}(Y_1)
  \;=\; C(Y_1)
        + \sum_{\vec{a} \in \Lambda(Y_1)} \beta(p^{\vec{a}})\, g\!\left(\frac{u}{p^{\vec{a}}}\right)
        + \sum_{Y_1 < p^{\vec{a}} \le u} \beta(p^{\vec{a}})\, S_{\chi^*}\!\left(\frac{u}{p^{\vec{a}}}\right),
\]
where $C(Y_1) := L(0, \chi^*)\sum_{\vec{a} \in \Lambda(Y_1)} \beta(p^{\vec{a}}) - S_{\tilde{f}}(Y_1)$ is constant in~$u$. Let $F_G(u) := \int_{Y_1}^u G(w)\, dw$; since $G$ is $L_B$-periodic with zero mean and $W' = M_0 L_B$, $F_G$ is absolutely continuous and $L_B$-periodic with $F_G(Y_1) = F_G(Y_1 + W') = 0$ and $\|F_G\|_\infty \le L_B \|G\|_{L^1(\R / L_B \Z)}$. We integrate each term against $G(u)\, du / W'$ over $[Y_1, Y_1 + W']$:
\begin{enumerate}
  \item \emph{Constant $C(Y_1)$:} $\int_{Y_1}^{Y_1 + W'} C(Y_1) G(u)\, du = 0$.
  \item \emph{Strip $Y_1 < p^{\vec{a}} \le u$:} Here $1 \le u / p^{\vec{a}} < 2$, so $S_{\chi^*}(u / p^{\vec{a}}) = 1$ and $\frac{1}{W'}\int_{p^{\vec{a}}}^{Y_1 + W'} G(u)\, du = -F_G(p^{\vec{a}}) / W'$, bounded by $M_0^{-1}\|G\|_{L^1} \ll_{q^*, t} X^{-2/3}\|G\|_{L^1}$. Summing $|\beta(p^{\vec{a}})| \le 2^d$ over the $O_{S}((\log X)^{d - 1})$ points in $(Y_1, 2 Y_1]$ yields $O_{q^*, S, t}((\log X)^{d - 1} X^{-2/3})\|G\|_{L^1}$.
  \item \emph{Zero-$S'$ points ($\vec{a} = (\vec{a}_0, \vec{0})$ with $\vec{a}_0 \in \overline{B}_0 := \prod_{p_i \in S_0} \{0, \dots, A_i\}$):} Since $p_0^{\vec{a}_0} \mid (L_B / q^*)$, every such term is $L_B$-periodic. Points $\vec{a}_0 \in B_0$ yield $c_0 \widetilde{H}_{B_0}(u)$, where $c_0 := \prod_{p_i \in S_0,\, p_i \nmid q^*} (1 - \chi^*(p_i)\overline{\alpha_i})$. The $(r_0 - 1)$-dimensional face $B_{\mathrm{zero}} := \overline{B}_0 \setminus B_0$ has $|B_{\mathrm{zero}}| \ll_S (\log X)^{r_0 - 1}$ and pointwise bound $2^{d + 1} q^* |B_{\mathrm{zero}}| \ll_{q^*, S} (\log X)^{r_0 - 1}$, contributing $O_{q^*, S}((\log X)^{r_0 - 1})\|G\|_{L^1}$.
  \item \emph{Remaining lattice points $\vec{a} \in \Lambda(Y_1) \setminus (\overline{B}_0 \times \{\vec{0}\})$:} For every such $\vec{a}$, write $\frac{L_B}{q^* p^{\vec{a}}} = \frac{Q_+}{Q_-}$ in lowest terms, where
  \[
    Q_+ \;:=\; \prod_{p_i \in S_0} p_i^{\max(0, A_i - a_i)} \;\le\; \frac{L_B}{q^*} \;\le\; Y_1^{1/3},
    \qquad
    Q_- \;:=\; \prod_{p_i \in S_0} p_i^{\max(0, a_i - A_i)} \prod_{p_j \in S'} p_j^{a_j} \;\ge\; 2.
  \]
  Put $I(p^{\vec{a}}) := \frac{1}{W'}\int_{Y_1}^{Y_1 + W'} g(u / p^{\vec{a}}) G(u)\, du$, and split at $T_* := Y_1^{1/2}$:
  \begin{itemize}
    \item \emph{Regime~1 ($Q_- > T_*$):} The piecewise-constant function $u \mapsto g(u / p^{\vec{a}})$ has at most $W' / p^{\vec{a}} + 1$ jumps on $[Y_1, Y_1 + W']$, each of size $\le 1$. Integration by parts using $F_G(Y_1) = F_G(Y_1 + W') = 0$ gives
    \[
      \bigl|I(p^{\vec{a}})\bigr|
      \;\le\; \frac{1}{W'}\left(\frac{W'}{p^{\vec{a}}} + 1\right)\|F_G\|_\infty
      \;\le\; \left(\frac{q^* Q_+}{Q_-} + \frac{L_B}{W'}\right)\|G\|_{L^1}
      \;\ll_{q^*, t}\; X^{-1/6}\|G\|_{L^1},
    \]
    since $Q_+ / Q_- \le Y_1^{1/3 - 1/2} = Y_1^{-1/6}$ and $M_0^{-1} \ll_{q^*, t} X^{-2/3}$. Summing over $|\Lambda(Y_1)| \ll_S (\log X)^d$ points gives $O_{q^*, S, t}((\log X)^d X^{-1/6})\|G\|_{L^1}$.
    \item \emph{Regime~2 ($2 \le Q_- \le T_*$):} Folding $[Y_1, Y_1 + M_0 L_B]$ into $M_0$ periods of length $L_B$ (keeping the base interval $[Y_1, Y_1 + L_B]$, since the inner sum is not $L_B$-periodic when $Q_- \nmid M_0$) gives
    \[
      I(p^{\vec{a}}) \;=\; \frac{1}{L_B}\int_{Y_1}^{Y_1 + L_B} G(u)\left(\frac{1}{M_0}\sum_{j = 0}^{M_0 - 1} g\!\left(\frac{u}{p^{\vec{a}}} + j\,\frac{q^* Q_+}{Q_-}\right)\right) du.
    \]
    Writing $M_0 = q_0 Q_- + r_0'$ ($0 \le r_0' < Q_-$), the incomplete block costs at most $\frac{2 q^* T_*}{M_0}\cdot\frac{1}{L_B}\int_{Y_1}^{Y_1 + L_B} |G(u)|\, du = \frac{2 q^* T_*}{M_0}\|G\|_{L^1} \ll_{q^*, t} X^{-1/6}\|G\|_{L^1}$ (by $L_B$-periodicity of $|G|$). For the $q_0$ complete $Q_-$-blocks, apply~\eqref{eq:Q-fold}:
    \begin{itemize}
      \item If $\gcd(Q_-, q^*) > 1$, every complete block vanishes almost everywhere, leaving at most $O_{q^*, t}(X^{-1/6})\|G\|_{L^1}$.
      \item If $\gcd(Q_-, q^*) = 1$, define $\vec{a}'_0 := \min(\vec{a}_0, \vec{A}_0) \in \overline{B}_0$ coordinatewise on~$S_0$; then $Q_-(u / p^{\vec{a}}) = u / p_0^{\vec{a}'_0}$, so the integrand $g(u / p_0^{\vec{a}'_0}) G(u)$ is now genuinely $L_B$-periodic and the $q_0$ complete blocks evaluate to
      \[
        \frac{q_0}{M_0}\,\overline{\chi^*(Q_-)}\cdot\frac{1}{L_B}\int_0^{L_B} g\!\left(\frac{u}{p_0^{\vec{a}'_0}}\right) G(u)\, du.
      \]
      Replacing $q_0 / M_0$ by $1 / Q_-$ changes the coefficient by less than $1 / M_0$, costing $O_{q^*, t}(X^{-2/3})\|G\|_{L^1}$.
    \end{itemize}
    Now group all Regime-2 terms with $\gcd(Q_-, q^*) = 1$ by their projection $\vec{a}'_0 \in \overline{B}_0$:
    \begin{itemize}
      \item If $\vec{a}_0 \not\le \vec{A}_0$ or $\vec{a}_0 \in B_{\mathrm{zero}}$, then $\vec{a}'_0$ lies in the $(r_0 - 1)$-dimensional boundary $\partial_+ B_0 \cup B_{\mathrm{zero}}$ (where $\partial_+ B_0 := \{\vec{a}'_0 \in \overline{B}_0 : a'_i = A_i \text{ for some } p_i \in S_0,\, p_i \nmid q^*\}$). For each such $\vec{a}'_0$, the sum of $|\beta(p^{\vec{a}})| / Q_-$ over all preimages $\vec{a}$ is bounded by $2^d \prod_{p \in S} \frac{p}{p - 1} = O_S(1)$, so these boundary projections contribute at most $O_{q^*, S}((\log X)^{r_0 - 1})\|G\|_{L^1}$.
      \item If $\vec{a}_0 \in B_0$ (so $\vec{a}'_0 = \vec{a}_0$) and $\vec{a}_{S'} \ne \vec{0}$ (with $a_j = 0$ for all $p_j \in S',\, p_j \mid q^*$), then $Q_- = \prod_{p_j \in S',\, p_j \nmid q^*} p_j^{a_j}$. Because $p_0^{\vec{a}_0} \le L_B / q^* \le Y_1^{1/3}$, every such $Q_- \le T_* = Y_1^{1/2}$ automatically satisfies $p^{\vec{a}} = p_0^{\vec{a}_0} Q_- \le Y_1^{5/6} \le Y_1$! Combining with the $Q_- = 1$ term from Step~3 multiplies $c_0 \alpha_0^{\vec{a}_0} g(u / p_0^{\vec{a}_0})$ by
      \[
        \sum_{\substack{Q_- = \prod_{p_j \in S',\, p_j \nmid q^*} p_j^{a_j} \le T_*}} \frac{\beta_{S'}(Q_-)\,\overline{\chi^*(Q_-)}}{Q_-}
        \;=\; \prod_{\substack{p_j \in S' \\ p_j \nmid q^*}} \left(1 + \sum_{a = 1}^\infty \bigl(\alpha_j - \chi^*(p_j)\bigr)\alpha_j^{a - 1}\,\frac{\overline{\chi^*(p_j)}^a}{p_j^a}\right) + E_{S'},
      \]
      where each Euler factor simplifies identically to $1 + \frac{\alpha_j\overline{\chi^*(p_j)} - 1}{p_j - \alpha_j\overline{\chi^*(p_j)}} = \frac{p_j - 1}{p_j - \alpha_j\overline{\chi^*(p_j)}}$, and by Rankin's trick with exponent $\frac{1}{2}$ the tail obeys $|E_{S'}| \le 2^d T_*^{-1/2}\prod_{p \in S'}(1 - p^{-1/2})^{-1} \ll_S X^{-1/4}$. Summing $|E_{S'}|\cdot 2 q^*$ over $|B_0| \ll_S (\log X)^{r_0}$ points contributes $O_{q^*, S}((\log X)^{r_0} X^{-1/4})\|G\|_{L^1}$.
    \end{itemize}
  \end{itemize}
\end{enumerate}
Collecting all error terms and combining with~\eqref{eq:proj-lhs} yields~\eqref{eq:subbox-proj} with $C_1 = C_1(q^*, S, t)$ independent of the values~$\alpha_i \in \D$.
\end{proof}

%======================================================================
\section{Chebotarev character interpolation and proof of Theorem~\ref{thm:kmpt-rat}}\label{sec:chebotarev}

We first prove that any finite tuple of roots of unity on any finite set of primes, together with any prescribed sign at~$-1$, is interpolated by a primitive Dirichlet character of coprime modulus.

\begin{lemma}[Kummer--Chebotarev character interpolation]\label{lem:chebotarev-interp}
Let $S_0 = \{p_1, \dots, p_r\}$ be a finite set of distinct primes, let $M_{\mathrm{forb}} \ge 1$ be any integer divisible by $\prod_{i = 1}^r p_i$ (e.g.\ $M_{\mathrm{forb}} = 2 q^*\prod_{p \in S} p$), let $\alpha_1, \dots, \alpha_r \in \mu_\infty$ be arbitrary roots of unity, and let $\varepsilon \in \{+1, -1\}$. Then there exists a primitive Dirichlet character $\psi \pmod m$ with $\gcd(m, M_{\mathrm{forb}}) = 1$ such that
\begin{equation}\label{eq:psi-interp}
  \psi(-1) \;=\; \varepsilon
  \qquad\text{and}\qquad
  \psi(p_i) \;=\; \alpha_i \quad (1 \le i \le r).
\end{equation}
Moreover, when $\alpha_1, \dots, \alpha_r \in \{+1, -1\}$, $\psi$ is a real quadratic character constructed solely via Quadratic Reciprocity and Dirichlet's theorem on primes in arithmetic progressions.
\end{lemma}

\begin{proof}
We construct $\psi$ as a product of primitive Dirichlet characters to pairwise distinct odd prime moduli not dividing $M_{\mathrm{forb}}$. First, choose an odd prime $m_0 \nmid M_{\mathrm{forb}}$ satisfying:
\begin{itemize}
  \item $m_0 \equiv 1 \pmod 8$ if $\varepsilon = +1$, and $m_0 \equiv 7 \pmod 8$ if $\varepsilon = -1$ (so $\bigl(\frac{-1}{m_0}\bigr) = \varepsilon$ and $\bigl(\frac{2}{m_0}\bigr) = +1$);
  \item for each odd prime $p_j \in S_0$, $m_0 \equiv 1 \pmod{p_j}$ if $\varepsilon = +1$ or $p_j \equiv 1 \pmod 4$, and $m_0 \equiv c_j \pmod{p_j}$ (a fixed quadratic non-residue mod~$p_j$) if $\varepsilon = -1$ and $p_j \equiv 3 \pmod 4$.
\end{itemize}
By the Chinese Remainder Theorem, Quadratic Reciprocity, and Dirichlet's theorem on primes in arithmetic progressions, infinitely many such primes~$m_0$ exist, and the Legendre character $\psi_0 := \bigl(\frac{\cdot}{m_0}\bigr)$ satisfies $\psi_0(-1) = \varepsilon$ and $\psi_0(p_j) = +1$ for all $1 \le j \le r$.

It remains, for each $i \in \{1, \dots, r\}$ with $\alpha_i \ne 1$, to construct an \emph{even} primitive character $\psi_i$ to a fresh modulus $m_i$ (coprime to $M_{\mathrm{forb}}$ and all previously chosen moduli) such that $\psi_i(-1) = +1$, $\psi_i(p_i) = \alpha_i$, and $\psi_i(p_j) = +1$ for all $j \ne i$. Write $\ord(\alpha_i) = 2^e K'$ with $e \ge 0$ and $K' \ge 1$ odd, and factor $\alpha_i = \alpha_i^{(2)} \alpha_i^{(\mathrm{odd})}$ uniquely with $\alpha_i^{(2)} \in \mu_{2^e}$ and $\alpha_i^{(\mathrm{odd})} \in \mu_{K'}$. It suffices to construct $\psi_i$ separately for $\alpha_i^{(\mathrm{odd})}$ (when $K' > 1$) and for $\alpha_i^{(2)}$ (when $e \ge 1$).
\begin{enumerate}
  \item \emph{Case $K' > 1$ (odd order):} Let $F := \Q(\zeta_{4 K'})$ and $E := F(p_1^{1/K'}, \dots, p_r^{1/K'})$. For any odd prime $\ell \mid K'$ and any exponents $0 \le c_j < \ell$ not all zero, $n := \prod_{j = 1}^r p_j^{c_j}$ is not an $\ell$-th power in~$F$: if $n = \gamma^\ell$ with $\gamma \in F$, then since $\zeta_\ell \in F$, the positive real root $\gamma_0 := n^{1/\ell} = \zeta_\ell^{-a}\gamma \in F \cap \R \subset \Q^{\mathrm{ab}}$ generates a real abelian (hence Galois) extension $\Q(\gamma_0) / \Q$ of degree $\ell \ge 3$ (irreducible since $n$ is not a rational $\ell$-th power), impossible because $X^\ell - n$ has only one real root. Consequently, no product $\prod_{j = 1}^r p_j^{c_j}$ with $0 \le c_j < K'$ not all zero lies in $(F^\times)^{K'}$: if $\prod_{j = 1}^r p_j^{c_j} = \alpha^{K'}$ ($\alpha \in F^\times$), set $d_0 := \gcd(K', c_1, \dots, c_r) < K'$ and pick an odd prime $\ell \mid (K' / d_0)$; taking $d_0$-th roots gives $\prod_{j = 1}^r p_j^{c_j / d_0} = \zeta_{d_0}^k \alpha^{K' / d_0} = (\zeta_{d_0 \ell}^k \alpha^{K' / (d_0 \ell)})^\ell \in (F^\times)^\ell$ (since $d_0 \ell \mid K' \implies \zeta_{d_0 \ell} \in F$), and reducing $c_j / d_0 \bmod \ell$ contradicts the prime-$\ell$ statement. By Kummer theory, $\Gal(E / F) \cong \mu_{K'}^r$ via $\sigma \mapsto \bigl(\sigma(p_j^{1/K'}) / p_j^{1/K'}\bigr)_{j = 1}^r$. By Chebotarev's density theorem applied to $E / F$, there exists a degree-$1$ prime ideal $\mathfrak{m}$ of $\cO_F$ unramified in~$E$ lying over a fresh rational prime $m'_i \nmid M_{\mathrm{forb}}$ (hence $m'_i \equiv 1 \pmod{4 K'}$) whose Frobenius $\mathrm{Frob}_{\mathfrak{m}}(E / F) \in \Gal(E / F)$ sends $p_i^{1/K'} \mapsto \alpha_i^{(\mathrm{odd})} p_i^{1/K'}$ and fixes $p_j^{1/K'}$ for $j \ne i$. The corresponding $K'$-th power residue character $\psi'_i \pmod{m'_i}$ (via $\cO_F / \mathfrak{m} \cong \Z / m'_i \Z$) satisfies $\psi'_i(-1) = (-1)^{(m'_i - 1)/K'} = +1$ (as $4 K' \mid (m'_i - 1)$), $\psi'_i(p_i) = \alpha_i^{(\mathrm{odd})}$, and $\psi'_i(p_j) = 1$ for $j \ne i$.
  \item \emph{Case $e = 1$ ($\alpha_i^{(2)} = -1$):} By Quadratic Reciprocity and Dirichlet's theorem, choose a fresh odd prime $m''_i \equiv 5 \pmod 8$ with $m''_i \equiv 1 \pmod{p_j}$ for all odd $p_j \in S_0$ if $p_i = 2$, or $m''_i \equiv 1 \pmod 8$ with $m''_i \equiv c_i \pmod{p_i}$ (quadratic non-residue) and $m''_i \equiv 1 \pmod{p_j}$ for all odd $p_j \ne p_i$ if $p_i$ is odd. Then $\psi''_i := \bigl(\frac{\cdot}{m''_i}\bigr)$ satisfies $\psi''_i(-1) = +1$, $\psi''_i(p_i) = -1$, and $\psi''_i(p_j) = +1$ for $j \ne i$.
  \item \emph{Case $e \ge 2$ and $p_i$ odd:} Set $F := \Q(\zeta_{2^{e + 1}})$ and $E := F(p_1^{1/2^e}, \dots, p_r^{1/2^e})$. Since $p_i$ is odd, $p_i$ is unramified in~$F$; for any prime ideal $\mathfrak{p} \mid p_i$ of $\cO_F$, we have $v_{\mathfrak{p}}(p_i) = 1$ and $v_{\mathfrak{p}}(p_j) = 0$ for all $j \ne i$. Hence any relation $p_i^{c_i}\prod_{j \ne i} p_j^{c_j} = \gamma^{2^e}$ ($\gamma \in F^\times$) yields $c_i = 2^e v_{\mathfrak{p}}(\gamma) \equiv 0 \pmod{2^e}$, so $p_i$ has exact order~$2^e$ modulo $\langle \{p_j : j \ne i\} \rangle (F^\times)^{2^e}$ and $\Gal\bigl(E / F(\{p_j^{1/2^e} : j \ne i\})\bigr) \cong \mu_{2^e}$ by Kummer theory. By Chebotarev's density theorem applied to $E / F$, there exists a degree-$1$ prime ideal $\mathfrak{m}$ of $\cO_F$ lying over a fresh rational prime $m''_i \nmid M_{\mathrm{forb}}$ ($m''_i \equiv 1 \pmod{2^{e + 1}}$) whose $2^e$-th power residue character $\psi''_i \pmod{m''_i}$ satisfies $\psi''_i(-1) = (-1)^{(m''_i - 1)/2^e} = +1$, $\psi''_i(p_i) = \alpha_i^{(2)}$, and $\psi''_i(p_j) = 1$ for $j \ne i$.
  \item \emph{Case $e \ge 2$ and $p_i = 2$:} Here $\sqrt{2} = \zeta_8 + \zeta_8^{-1} \in \Q(\zeta_8)$, so we lift the order by one power of~$2$: put $F := \Q(\zeta_{2^{e + 2}})$ and $E := F\bigl(2^{1/2^{e + 1}},\, \{p_j^{1/2^{e + 1}} : p_j \text{ odd}\}\bigr)$. On one hand, $2^{2^e} = (\sqrt{2})^{2^{e + 1}} \in (F^\times)^{2^{e + 1}}$; on the other hand, if $2^{2^{e - 1}} = \gamma^{2^{e + 1}}$ ($\gamma \in F^\times$), then $2 = \zeta_{2^{e - 1}}^k \gamma^4 = (\zeta_{2^{e + 1}}^k \gamma)^4$ (since $\zeta_{2^{e + 1}} \in F$), and multiplying by a power of $i \in F$ puts the real root $2^{1/4} \in F \subset \Q^{\mathrm{ab}}$, impossible since $\Q(2^{1/4}) / \Q$ is non-Galois. Thus $2$ has exact order~$2^e$ in $F^\times / (F^\times)^{2^{e + 1}}$. Moreover, for any relation $2^{c_0}\prod_{p_j \text{ odd}} p_j^{c_j} = \gamma^{2^{e + 1}}$ ($\gamma \in F^\times$), evaluating $v_{\mathfrak{p}_j}$ at a prime ideal $\mathfrak{p}_j \mid p_j$ (unramified in~$F$) forces $2^{e + 1} \mid c_j$ for every odd $p_j$, leaving $2^{c_0} \in (F^\times)^{2^{e + 1}}$ and hence $2^e \mid c_0$. By Kummer theory, $\Gal(E / F) \cong \mu_{2^e} \times \prod_{p_j \text{ odd}} \mu_{2^{e + 1}}$. Since $\alpha_i^{(2)} \in \mu_{2^e}$, Chebotarev's density theorem applied to $E / F$ yields a degree-$1$ prime ideal $\mathfrak{m}$ of $\cO_F$ over a fresh rational prime $m''_i \nmid M_{\mathrm{forb}}$ ($m''_i \equiv 1 \pmod{2^{e + 2}}$) whose $2^{e + 1}$-th power residue character $\psi''_i \pmod{m''_i}$ satisfies $\psi''_i(-1) = (-1)^{(m''_i - 1)/2^{e + 1}} = +1$, $\psi''_i(2) = \alpha_i^{(2)}$, and $\psi''_i(p_j) = 1$ for all odd $p_j \in S_0$.
\end{enumerate}
Multiplying $\psi_0$ with all constructed $\psi'_i, \psi''_i$ (which have pairwise distinct odd prime moduli coprime to $M_{\mathrm{forb}}$) yields a primitive character $\psi \pmod m$ satisfying~\eqref{eq:psi-interp}.
\end{proof}

Next we prove that the twisted rational-orbit averages of $g(q^* x)$ cannot all vanish.

\begin{lemma}[Exact Fourier--Dirichlet orbit non-vanishing]\label{lem:orbit-nonvanish}
Let $\chi^* \pmod{q^*}$ ($q^* > 1$) be primitive, let $S_0 = \{p_1, \dots, p_r\}$, and let $\psi \pmod m$ ($m > 1$) be a primitive Dirichlet character with $\gcd(m, q^*\prod_{i = 1}^r p_i) = 1$ and $\psi(-1) = -\chi^*(-1)$. Denote by $H_m := \langle p_1, \dots, p_r \rangle \le (\Z / m\Z)^\times$ the subgroup generated by~$S_0$ modulo~$m$, and for each $r_1 \in (\Z / m\Z)^\times$ define the twisted orbit average
\begin{equation}\label{eq:orbit-avg-def}
  A(m, r_1) \;:=\; \frac{1}{|H_m|} \sum_{u \in H_m} \overline{\psi(u)}\, g\!\left(\frac{q^* r_1 u}{m}\right).
\end{equation}
Then
\begin{equation}\label{eq:orbit-L1-id}
  \sum_{r_1 \in (\Z / m\Z)^\times} \overline{\psi(r_1)}\, A(m, r_1)
  \;=\; 2\, C_{\chi^*}\,\tau(\overline{\psi})\, L(1,\, \overline{\chi^*}\psi) \;\ne\; 0.
\end{equation}
In particular, there exists $r_1 \in (\Z / m\Z)^\times$ such that
\begin{equation}\label{eq:orbit-max-lower}
  \bigl|A(m, r_1)\bigr| \;\ge\; \frac{\sqrt{q^* m}}{\pi\,\varphi(m)}\,\bigl|L(1,\, \overline{\chi^*}\psi)\bigr| \;>\; 0.
\end{equation}
\end{lemma}

\begin{proof}
Substituting $w \equiv r_1 u \pmod m$ in the inner sum of~\eqref{eq:orbit-avg-def} gives
\begin{align*}
  \sum_{r_1 \in (\Z / m\Z)^\times} \overline{\psi(r_1)}\, A(m, r_1)
  &\;=\; \frac{1}{|H_m|} \sum_{u \in H_m} \sum_{r_1 \in (\Z / m\Z)^\times} \overline{\psi(r_1 u)}\, g\!\left(\frac{q^* r_1 u}{m}\right) \\
  &\;=\; \sum_{w \in (\Z / m\Z)^\times} \overline{\psi(w)}\, g\!\left(\frac{q^* w}{m}\right).
\end{align*}
Since $\gcd(m, q^*) = 1$ and $\gcd(w, m) = 1$, we have $q^* w / m \notin \Z$ for every $w \in (\Z / m\Z)^\times$, so the Fourier series~\eqref{eq:g-fourier} converges pointwise at $v = q^* w / m$. Interchanging the finite sum over~$w$ with $\lim_{R \to \infty} \sum_{1 \le |k| \le R}$ and using the exact Gauss-sum identity $\sum_{w \in (\Z / m\Z)^\times} \overline{\psi(w)} e(k w / m) = \psi(k)\,\tau(\overline{\psi})$ (valid for \emph{every} $k \in \Z$ because $\overline{\psi}$ is primitive modulo~$m$; see~\cite[Ch.~9]{Dav2000}) yields
\begin{align*}
  \sum_{w \in (\Z / m\Z)^\times} \overline{\psi(w)}\, g\!\left(\frac{q^* w}{m}\right)
  &\;=\; C_{\chi^*}\,\tau(\overline{\psi}) \lim_{R \to \infty} \sum_{1 \le |k| \le R} \frac{\overline{\chi^*(k)}\,\psi(k)}{k} \\
  &\;=\; C_{\chi^*}\,\tau(\overline{\psi})\,\bigl(1 - (\overline{\chi^*}\psi)(-1)\bigr)\, L(1,\, \overline{\chi^*}\psi).
\end{align*}
Because $\chi^*$ is primitive modulo~$q^*$, $\psi$ is primitive modulo~$m$, and $\gcd(q^*, m) = 1$, the product $\overline{\chi^*}\psi$ is a primitive Dirichlet character modulo $q^* m > 1$ (hence non-principal), so $L(1, \overline{\chi^*}\psi) \ne 0$ by Dirichlet's theorem~\cite[Ch.~4]{Dav2000}. Moreover, $(\overline{\chi^*}\psi)(-1) = \overline{\chi^*(-1)}\,\psi(-1) = -1$ by hypothesis, giving $1 - (\overline{\chi^*}\psi)(-1) = 2$ and proving~\eqref{eq:orbit-L1-id}. Since $|C_{\chi^*}| = \sqrt{q^*} / (2\pi)$ and $|\tau(\overline{\psi})| = \sqrt{m}$, the triangle inequality gives~\eqref{eq:orbit-max-lower}.
\end{proof}

We now prove both parts of Theorem~\ref{thm:kmpt-rat}, recording the quantitative statement of Part~(a) explicitly for later reuse in Theorem~\ref{thm:liouville}.

\begin{proof}[Proof of Theorem~\ref{thm:kmpt-rat}]
\emph{Part~(a).} Apply Lemma~\ref{lem:chebotarev-interp} to $S_0 := S_{\mathrm{rat}} = \{p_1, \dots, p_r\}$ with $M_{\mathrm{forb}} := 2 q^* \prod_{p \in S} p$, $\alpha_i := \tilde{f}(p_i) \in \mu_\infty$, and $\varepsilon := -\chi^*(-1)$ to obtain a primitive Dirichlet character $\psi \pmod m$ with $\gcd(m, M_{\mathrm{forb}}) = 1$, $\psi(-1) = -\chi^*(-1)$, and $\psi(p_i) = \alpha_i$ ($1 \le i \le r$). By Lemma~\ref{lem:orbit-nonvanish}, choose $r_1 \in (\Z / m\Z)^\times$ with $|A(m, r_1)| > 0$.

Let $X \ge X_0(f)$ be large, and apply Proposition~\ref{prop:subbox-proj} with $S_0 = S_{\mathrm{rat}}$ ($r_0 = r$), giving $B_0$, $L_B = q^*\prod_{i = 1}^r p_i^{A_i}$, and $\widetilde{H}_{B_0}(u) = \sum_{\vec{a} \in B_0} \alpha_0^{\vec{a}} g(u / p_0^{\vec{a}})$. Consider the rational point
\[
  u_0 \;:=\; \frac{r_1}{m}\, L_B \;=\; \frac{r_1}{m}\, q^*\prod_{i = 1}^{r} p_i^{A_i} \;\in\; \R / L_B \Z,
\]
and fix the $L_B$-periodic test function
\begin{equation}\label{eq:spike-test}
  G_{u_0}(u) \;:=\; \frac{L_B}{2\varepsilon_0}\,\ind_{|u - u_0| < \varepsilon_0 \pmod{L_B}} \;-\; 1,
  \qquad
  \varepsilon_0 \;:=\; \frac{1}{4 m}.
\end{equation}
Clearly $\int_0^{L_B} G_{u_0}(u)\, du = 0$ and $\|G_{u_0}\|_{L^1(\R / L_B \Z)} \le 2$ (independent of $m$ and~$X$). For every $u \in (u_0 - \varepsilon_0, u_0 + \varepsilon_0)$ and every $\vec{a} \in B_0$, writing $\vec{b} := \vec{A}_0 - \vec{a}$ gives
\[
  \frac{u}{p_0^{\vec{a}}} \;=\; \frac{q^* r_1 p_0^{\vec{b}}}{m} \;+\; \frac{u - u_0}{p_0^{\vec{a}}}.
\]
Because $\gcd(q^* r_1 p_0^{\vec{b}}, m) = 1$, the rational number $q^* r_1 p_0^{\vec{b}} / m$ lies at distance at least $1 / m$ from every integer (the only possible jump points of~$g$), while $|(u - u_0) / p_0^{\vec{a}}| < \frac{1}{4 m}$. Hence $g(u / p_0^{\vec{a}}) = g(q^* r_1 p_0^{\vec{b}} / m)$ identically for all $u \in (u_0 - \varepsilon_0, u_0 + \varepsilon_0)$, and consequently (since $\int_0^{L_B} \widetilde{H}_{B_0} = 0$)
\[
  \frac{1}{L_B}\int_0^{L_B} \widetilde{H}_{B_0}(u)\, G_{u_0}(u)\, du
  \;=\; \widetilde{H}_{B_0}(u_0)
  \;=\; \alpha_0^{\vec{A}_0} \sum_{\vec{b} \in \widetilde{B}_0} \overline{\psi(p_0^{\vec{b}})}\, g\!\left(\frac{q^* r_1 p_0^{\vec{b}}}{m}\right),
\]
where $\widetilde{B}_0 := \vec{A}_0 - B_0 = \prod_{p_i \mid q^*} \{0, \dots, A_i\} \times \prod_{p_i \nmid q^*} \{0, \dots, A_i - 1\}$. Set $L_i := \ord_m(p_i) \le m$ for $1 \le i \le r$. Partitioning each side of $\widetilde{B}_0$ into $\lfloor |\widetilde{B}_{0, i}| / L_i \rfloor$ complete blocks of length $L_i$ plus a remainder $< L_i$ leaves at most $O_{r, m}((\log X)^{r - 1})$ remainder terms. On each complete block $\prod_{i = 1}^r \{0, \dots, L_i - 1\}$, the group homomorphism $\vec{b} \mapsto p_0^{\vec{b}} \bmod m$ from $\prod_{i = 1}^r (\Z / L_i \Z)$ onto $H_m$ is uniform (every $u \in H_m$ has exact multiplicity $\frac{\prod_{i = 1}^r L_i}{|H_m|}$), so each complete block sums to $\bigl(\prod_{i = 1}^r L_i\bigr) A(m, r_1)$! Thus
\begin{equation}\label{eq:HB0-eval}
  \bigl|\widetilde{H}_{B_0}(u_0)\bigr|
  \;=\; |B_0|\,\bigl|A(m, r_1)\bigr| \;+\; O_{q^*, S, m}\!\bigl((\log X)^{r - 1}\bigr).
\end{equation}
Since $|B_0| \sim \frac{(\log X)^r}{(3 r)^r \prod_{i = 1}^r \log p_i}$ and $|c_{\mathrm{eff}}(S_{\mathrm{rat}})|\,|A(m, r_1)| > 0$, substituting~\eqref{eq:spike-test} ($\|G_{u_0}\|_{L^1} \le 2$) and~\eqref{eq:HB0-eval} into~\eqref{eq:subbox-proj} yields~\eqref{eq:rat-lower} for all sufficiently large $X \ge X_0(f)$, with explicit asymptotic lower constant
\begin{equation}\label{eq:explicit-const}
  c_-(f) \;:=\; \frac{\bigl|c_{\mathrm{eff}}(S_{\mathrm{rat}})\bigr|\,\bigl|A(m, r_1)\bigr|}{16\,(3 r)^r \prod_{i = 1}^r \log p_i} \;>\; 0.
\end{equation}
When $S_{\mathrm{rat}} = S_1$ with $|S_1| \ge 1$, pairing~\eqref{eq:rat-lower} with~\eqref{eq:trivial-upper} gives~\eqref{eq:rat-sharp}; when $S_1 = \emptyset$, $\|S_f\|_{L^\infty([1, X])} \ge |S_f(1)| = 1$ paired with~\eqref{eq:trivial-upper} yields~\eqref{eq:rat-sharp} trivially.

\medskip\noindent\emph{Part~(b).} Now suppose $S_1 = \{p_1\}$ ($d_1 = 1$), with $\alpha_1 := \tilde{f}(p_1) \in S^1$ arbitrary (possibly irrational). Apply Proposition~\ref{prop:subbox-proj} with $S_0 = \{p_1\}$ ($r_0 = 1$), giving $A_1 = \lfloor \frac{\log Y_1}{3 \log p_1} \rfloor$, $B_0 = \{0, \dots, A_1\}$ (if $p_1 \mid q^*$) or $\{1, \dots, A_1\}$ (if $p_1 \nmid q^*$), and $L_B = q^* p_1^{A_1}$. Writing $x := u / L_B \in \R / \Z$ and $b := A_1 - a$, we have
\[
  \widetilde{H}_{B_0}(L_B x) \;=\; \sum_{b \in \widetilde{B}_0} \alpha_1^{A_1 - b}\, g\bigl(q^* p_1^b x\bigr)
  \qquad\text{in } L^2(\T).
\]
Fix an integer $h_0 \ge 1$ such that $p_1^{h_0} \ge 100$ (so $p_1^{h_0} \ge 3$ and every integer $n = \sum_{j = 0}^{M_1 - 1} \varepsilon_j p_1^{h_0 j}$ with $\varepsilon_j \in \{-1, 0, +1\}$ has a \emph{unique} representation), put $M_1 := \lfloor (A_1 - 1) / h_0 \rfloor$, and define the lacunary Riesz product on $\R / L_B \Z$
\[
  G_{\mathrm{Riesz}}(L_B x) \;:=\; \prod_{j = 0}^{M_1 - 1} \left(1 + \frac{1}{2}\Re\!\bigl(\theta_j\, e(p_1^{h_0 j} x)\bigr)\right) \;-\; 1,
\]
with phases $\theta_j \in S^1$ chosen below. Because $1 + \frac{1}{2}\Re(\cdot) \ge \frac{1}{2} > 0$ everywhere and the constant term in the trigonometric expansion is uniquely~$1$, we have $\int_0^1 G_{\mathrm{Riesz}}(L_B x)\, dx = 0$ and $\|G_{\mathrm{Riesz}}\|_{L^1(\R / L_B \Z)} \le \int_0^1 (G_{\mathrm{Riesz}} + 1)\, dx + 1 = 2$.

Expanding the Riesz product yields
\[
  G_{\mathrm{Riesz}}(L_B x) \;=\; \sum_{\emptyset \ne I \subseteq \{0, \dots, M_1 - 1\}} \sum_{\varepsilon \in \{\pm 1\}^I} 4^{-|I|}\!\left(\prod_{j \in I} \theta_j^{(\varepsilon_j)}\right) e\!\left(\sum_{j \in I} \varepsilon_j p_1^{h_0 j} x\right),
\]
where $\theta_j^{(+1)} := \theta_j$ and $\theta_j^{(-1)} := \overline{\theta_j}$. We compute $\cI := \int_0^1 \widetilde{H}_{B_0}(L_B x)\, G_{\mathrm{Riesz}}(L_B x)\, dx$ term-by-term via~\eqref{eq:g-fourier} (Parseval in $L^2(\T)$):
\begin{itemize}
  \item \emph{Single-index terms $|I| = 1$ ($I = \{j\}$):} A mode $k p_1^b$ of $\widetilde{H}_{B_0}$ matches $+p_1^{h_0 j}$ (paired with $\frac{1}{4}\overline{\theta_j} e(-p_1^{h_0 j} x)$) iff $k = p_1^\ell$ and $b = h_0 j - \ell$ ($0 \le \ell \le h_0 j$). Hence the coefficient of $\frac{1}{4}\overline{\theta_j}$ equals $\alpha_1^{A_1 - h_0 j} \gamma_j$, where
  \[
    \gamma_j \;:=\; C_{\chi^*} \sum_{\ell = 0}^{h_0 j} \left(\frac{\alpha_1\overline{\chi^*(p_1)}}{p_1}\right)^{\!\ell}
    \;=\; \frac{C_{\chi^*}}{1 - \alpha_1\overline{\chi^*(p_1)} / p_1} \;+\; O\bigl(|C_{\chi^*}|\, p_1^{-h_0 j}\bigr)
  \]
  satisfies $|\gamma_j| \ge \frac{2}{3}|C_{\chi^*}| - O(|C_{\chi^*}| p_1^{-h_0 j})$ (and $\gamma_j = C_{\chi^*}$ when $p_1 \mid q^*$). Similarly, the frequency $-p_1^{h_0 j}$ (paired with $\frac{1}{4}\theta_j e(p_1^{h_0 j} x)$) corresponds to $k = -p_1^\ell$, whose coefficient is $-\overline{\chi^*(-1)} = -\chi^*(-1)$ times $\alpha_1^{A_1 - h_0 j}\gamma_j$. Thus the total $|I| = 1$ contribution at index~$j$ equals $\frac{1}{4}\alpha_1^{A_1 - h_0 j}\gamma_j\bigl(\overline{\theta_j} - \chi^*(-1)\theta_j\bigr)$. Fix $\theta_* \in \{1, i\}$ with $\theta_*^2 = -\chi^*(-1)$ (so $\overline{\theta_*} - \chi^*(-1)\theta_* = 2\overline{\theta_*}$), and set $\theta_j := \sigma_j \theta_*$ with signs $\sigma_j \in \{+1, -1\}$, turning the $|I| = 1$ sum into $\frac{1}{2}\sum_{j = 0}^{M_1 - 1} \sigma_j z_j$ where $z_j := \alpha_1^{A_1 - h_0 j}\gamma_j\overline{\theta_*}$. Since $\int_0^{2\pi} |\Re(\e^{i\phi} z_j)|\,\frac{d\phi}{2\pi} = \frac{2}{\pi}|z_j|$, averaging over $\phi \in [0, 2\pi)$ gives a single angle $\phi_0$ with $\sum_{j = 0}^{M_1 - 1} |\Re(\e^{i\phi_0} z_j)| \ge \frac{2}{\pi}\sum_{j = 0}^{M_1 - 1} |z_j|$. Choosing $\sigma_j := \operatorname{sgn}(\Re(\e^{i\phi_0} z_j)) \in \{+1, -1\}$ yields a total $|I| = 1$ contribution of modulus at least
  \[
    \frac{1}{2}\sum_{j = 0}^{M_1 - 1} \bigl|\Re(\e^{i\phi_0} z_j)\bigr|
    \;\ge\; \frac{1}{\pi}\sum_{j = 0}^{M_1 - 1} |\gamma_j|
    \;\ge\; \frac{2}{3\pi}|C_{\chi^*}|\, M_1 - O_{q^*}(1)
    \;\ge\; \frac{1}{5}|C_{\chi^*}|\, M_1 - O_{q^*}(1).
  \]
  \item \emph{Multi-index terms $|I| \ge 2$:} For any $I$ with $|I| \ge 2$, let $j_0 := \min I$ and $j_1 := \max I$ ($\ell_I := j_1 - j_0 \ge 1$). Then $n := \sum_{j \in I} \varepsilon_j p_1^{h_0 j} = p_1^{h_0 j_0} k'$ where $p_1 \nmid k'$ and $|k'| \ge p_1^{h_0 \ell_I} - \sum_{s = 0}^{\ell_I - 1} p_1^{h_0 s} \ge \frac{1}{2} p_1^{h_0 \ell_I}$. Writing $k p_1^b = \pm n$ forces $k = \pm k' p_1^\nu$ ($\nu \ge 0$), so $|\widehat{g}(k)| \le 2 |C_{\chi^*}| p_1^{-h_0 \ell_I - \nu}$, and summing over $\nu \ge 0$ multiplies by $\le 2$. Summing over all $I$ with $|I| \ge 2$ and $\min I = j_0$ (grouping by $\ell_I = j_1 - j_0 \ge 1$ and noting $\sum_{I' \subset (j_0, j_1)} 2^{|I'|} 4^{-|I'| - 2} = \frac{1}{16}(3/2)^{\ell_I - 1}$ times $4$ signs for $j_0, j_1$) bounds the entire multi-index tail by
  \[
    M_1 \cdot 4 |C_{\chi^*}| \sum_{\ell = 1}^{\infty} p_1^{-h_0 \ell}\cdot \frac{1}{4}\left(\frac{3}{2}\right)^{\ell - 1}
    \;=\; \frac{M_1 |C_{\chi^*}|}{p_1^{h_0} - 3/2}
    \;\le\; \frac{1}{90}|C_{\chi^*}|\, M_1,
  \]
  since $p_1^{h_0} \ge 100$.
\end{itemize}
Therefore $|\cI| \ge (\frac{1}{5} - \frac{1}{90})|C_{\chi^*}| M_1 - O_{q^*}(1) \gg_f \log X$. Inserting $\|G_{\mathrm{Riesz}}\|_{L^1} \le 2$ into~\eqref{eq:subbox-proj} yields $\|S_f\|_{L^\infty([1, X])} \gg_f \log X$, proving~\eqref{eq:d1-sharp}.
\end{proof}

%======================================================================
\section{Furstenberg measure rigidity and proof of Theorem~\ref{thm:furstenberg-wall}}\label{sec:furstenberg}

\begin{proof}[Proof of Theorem~\ref{thm:furstenberg-wall}]
Here $f : \N \to S^1$, so $S_1 = S = \{p_1, \dots, p_d\} \supseteq \{p : p \mid q^*\}$ with $d \ge 2$, $\alpha_i := \tilde{f}(p_i) \in S^1$, $\alpha_{i_0} \notin \mu_\infty$, and $f(p_{i_1}) \ne 1$. By Lemma~\ref{lem:fourier-fold}(d),
\[
  S_f(N) \;=\; N^{it} \sum_{\vec{a} \in \Lambda(N)} \beta(p^{\vec{a}})\, g\!\left(\frac{N}{p^{\vec{a}}}\right)
               \;+\; L(-it, \chi^*) \sum_{\vec{a} \in \Lambda(N)} \beta_f(p^{\vec{a}})
               \;+\; O_f\!\bigl((\log N)^{d - 1}\bigr).
\]
We first verify that the $L(-it, \chi^*)$ term is $O_f((\log N)^{d - 1})$: because $f(p_{i_1}) \ne 1$, summing the geometric series in coordinate~$i_1$ up to $M_{i_1} := \lfloor \log\bigl(N / \prod_{j \ne i_1} p_j^{a_j}\bigr) / \log p_{i_1} \rfloor$ for each fixed tuple $(a_j)_{j \ne i_1}$ gives
\[
  \left|\sum_{\substack{a_{i_1} \ge 1 \\ p^{\vec{a}} \le N}} \beta_f(p^{\vec{a}})\right|
  \;\le\; 2^d\,\left|\sum_{a_{i_1} = 1}^{M_{i_1}} f(p_{i_1})^{a_{i_1}}\right|
  \;\le\; \frac{2^{d + 1}}{|1 - f(p_{i_1})|},
\]
so summing over the $O_f((\log N)^{d - 1})$ tuples $(a_j)_{j \ne i_1}$ and adding the $a_{i_1} = 0$ face gives $\sum_{\vec{a} \in \Lambda(N)} \beta_f(p^{\vec{a}}) = O_f((\log N)^{d - 1})$. Likewise, on the interior subset
\[
  \Lambda^{\circ}(N) \;:=\; \bigl\{\vec{a} \in \Lambda(N) : a_i \ge 1 \text{ for all } p_i \nmid q^*\bigr\},
\]
we have $\beta(p^{\vec{a}}) = c_0\,\alpha^{\vec{a}}$, where $c_0 := \prod_{p_i \nmid q^*}(1 - \chi^*(p_i)\overline{\alpha_i}) \ne 0$, while the boundary complement $\Lambda(N) \setminus \Lambda^\circ(N)$ has cardinality $O_f((\log N)^{d - 1})$. Since $|\Lambda(N)| \sim (\log N)^d / \bigl(d!\prod_{i = 1}^d \log p_i\bigr)$, our hypothesis $\liminf_{k \to \infty} |S_f(N_k)| / (\log N_k)^d > 0$ yields $c_1 > 0$ such that for all large~$k$,
\begin{equation}\label{eq:emp-lower}
  \left|\int_{\T \times S^1} g(q^* x)\, z\,\mathrm{d}\nu_k(x, z)\right| \;\ge\; c_1,
  \qquad
  \nu_k \;:=\; \frac{1}{|\Lambda(N_k)|} \sum_{\vec{a} \in \Lambda(N_k)} \delta_{\bigl(\{N_k / (q^* p^{\vec{a}})\},\, \alpha^{\vec{a}}\bigr)} \in \cP(\T \times S^1).
\end{equation}

Let $\mu \in \cP(\T)$ be any weak-$*$ cluster point of the marginals $\mu_{N_k} = \pi_* \nu_k$, and pass to a further subsequence along which $\nu_k \Rightarrow \nu \in \cP(\T \times S^1)$ weakly-$*$ (so $\pi_* \nu = \mu$). Define the $d$ commuting continuous surjective endomorphisms $T_i : \T \times S^1 \to \T \times S^1$ ($1 \le i \le d$) by
\[
  T_i(x, z) \;:=\; \bigl(p_i x \bmod 1,\;\; \alpha_i^{-1} z\bigr).
\]
We establish four properties of~$\nu$ and~$\mu$:

\smallskip\noindent\emph{Step~1: $\mathbb{Z}_{\ge 0}^d$-invariance.} For every $i \in \{1, \dots, d\}$ and every $\vec{a} \in \Lambda(N_k)$ with $a_i \ge 1$, putting $\vec{a}' := \vec{a} - e_i \in \Lambda(N_k)$ gives
\[
  T_i\!\left(\left\{\frac{N_k}{q^* p^{\vec{a}}}\right\},\; \alpha^{\vec{a}}\right)
  \;=\; \left(\left\{\frac{N_k}{q^* p^{\vec{a}'}}\right\},\; \alpha^{\vec{a}'}\right).
\]
The map $\vec{a} \mapsto \vec{a} - e_i$ sends $\Lambda(N_k) \cap \{a_i \ge 1\}$ bijectively onto $\Lambda(N_k / p_i)$, and both $\Lambda(N_k) \cap \{a_i = 0\}$ and $\Lambda(N_k) \setminus \Lambda(N_k / p_i)$ have cardinality $O_S((\log N_k)^{d - 1}) = o(|\Lambda(N_k)|)$. Hence for every continuous $\phi \in C(\T \times S^1)$, $\int \phi \circ T_i\,\mathrm{d}\nu_k - \int \phi\,\mathrm{d}\nu_k \to 0$, proving $(T_i)_* \nu = \nu$ (and therefore $(\times p_i)_* \mu = \mu$) for every $1 \le i \le d$.

\smallskip\noindent\emph{Step~2: Automatic zero-measure continuity of $g(q^* x)$.} By Lemma~\ref{lem:fourier-fold}(a), $g(q^* x)$ is constant equal to $-L(0, \chi^*)$ on the open interval $(-\frac{1}{q^*}, \frac{1}{q^*}) \subset \T$, so its set of discontinuities on~$\T$ is contained in the finite set $\cJ^* := \{1 / q^*, 2 / q^*, \dots, (q^* - 1) / q^*\}$. Write $q^* = \prod_{p_i \mid q^*} p_i^{e_i}$. Because $\{p : p \mid q^*\} \subseteq S$, the map $T_{q^*} := \prod_{p_i \mid q^*} (\times p_i)^{e_i}$ preserves~$\mu$, fixes~$0$, and maps all of $\cJ^*$ into $\{0\}$. Consequently,
\[
  \mu(\{0\}) \;=\; \mu\bigl(T_{q^*}^{-1}(\{0\})\bigr) \;\ge\; \mu(\{0\}) + \mu(\cJ^*)
  \;\implies\; \mu(\cJ^*) \;=\; 0.
\]
Hence the bounded Borel function $(x, z) \mapsto g(q^* x)\, z$ is continuous $\nu$-almost everywhere on $\T \times S^1$. By the Portmanteau theorem and~\eqref{eq:emp-lower},
\begin{equation}\label{eq:nu-nonzero}
  \left|\int_{\T \times S^1} g(q^* x)\, z\,\mathrm{d}\nu(x, z)\right| \;\ge\; c_1 \;>\; 0.
\end{equation}

\smallskip\noindent\emph{Step~3: Ergodic decomposition.} By the Choquet ergodic decomposition theorem for the continuous action of the countable abelian semigroup $\Z_{\ge 0}^d$ on the compact metric space $\T \times S^1$, there exists a Borel probability measure~$\rho$ on the space of ergodic $\{T_1, \dots, T_d\}$-invariant Borel probability measures on $\T \times S^1$ such that $\nu = \int \nu_\omega\,\mathrm{d}\rho(\omega)$ (and hence $\mu = \int \mu_\omega\,\mathrm{d}\rho(\omega)$, where each $\mu_\omega := \pi_* \nu_\omega$ is an \emph{ergodic} $(\times p_1, \dots, \times p_d)$-invariant probability measure on~$\T$). By~\eqref{eq:nu-nonzero}, the set of $\omega$ with $\int_{\T \times S^1} g(q^* x)\, z\,\mathrm{d}\nu_\omega \ne 0$ has strictly positive $\rho$-measure.

\smallskip\noindent\emph{Step~4: Vanishing on both positive-entropy and atomic ergodic components.} Fix any ergodic component $\nu_\omega$ with marginal $\mu_\omega = \pi_* \nu_\omega$.
\begin{itemize}
  \item \emph{Case~1: $h_{\mu_\omega}(\times p_i) > 0$ for some $i \in \{1, \dots, d\}$ (or $\mu_\omega = \Leb_\T$).} Since $d \ge 2$ and $p_1, \dots, p_d$ are distinct primes, $\langle S \rangle$ is a nonlacunary multiplicative semigroup. By Rudolph's measure-rigidity theorem~\cite{Rud1990} (and Johnson's extension~\cite{Joh1992}), $\mu_\omega = \Leb_\T$. Let $h_\omega(x) := \E_{\nu_\omega}[z \mid x] \in L^\infty(\T, \Leb_\T) \subset L^2(\T)$ be the conditional expectation of~$z$ given~$x$. For every $k \in \Z$ and every $i \in \{1, \dots, d\}$, $(T_i)_* \nu_\omega = \nu_\omega$ yields
  \[
    \widehat{h_\omega}(k)
    \;=\; \int_{\T \times S^1} e(-k x)\, z\,\mathrm{d}\nu_\omega
    \;=\; \int_{\T \times S^1} e(-p_i k x)\,\alpha_i^{-1} z\,\mathrm{d}\nu_\omega
    \;=\; \alpha_i^{-1}\,\widehat{h_\omega}(p_i k).
  \]
  Thus $|\widehat{h_\omega}(p_i^m k)| = |\widehat{h_\omega}(k)|$ for all $m \ge 0$. For $k \ne 0$, the integers $\{p_i^m k\}_{m \ge 0}$ are pairwise distinct, while $\sum_{n \in \Z} |\widehat{h_\omega}(n)|^2 = \|h_\omega\|_{L^2}^2 \le 1 < \infty$, forcing $\widehat{h_\omega}(k) = 0$ for every $k \ne 0$. At $k = 0$, $\widehat{h_\omega}(0) = \alpha_{i_0}^{-1}\widehat{h_\omega}(0)$ with $\alpha_{i_0} \ne 1$ forces $\widehat{h_\omega}(0) = 0$ as well. Hence $h_\omega = 0$ a.e., and therefore $\int_{\T \times S^1} g(q^* x)\, z\,\mathrm{d}\nu_\omega = \int_\T g(q^* x)\, h_\omega(x)\, dx = 0$.
  \item \emph{Case~2: $\mu_\omega$ has an atom.} Suppose $\mu_\omega(\{x_0\}) = \delta > 0$ for some $x_0 \in \T$. For any map $T = \times p_i$ preserving $\mu_\omega$, $x \in T^{-1}(\{T(x)\})$ implies $\mu_\omega(\{T(x)\}) = \mu_\omega(T^{-1}(\{T(x)\})) \ge \mu_\omega(\{x\})$. Hence every point in the forward semigroup orbit $\cO := \{p^{\vec{m}} x_0 \bmod 1 : \vec{m} \in \Z_{\ge 0}^d\}$ has $\mu_\omega$-mass at least~$\delta$, forcing $|\cO| \le \delta^{-1} < \infty$. Since $\cO$ is finite and forward-invariant, its minimal recurrent subset $\cO_{\mathrm{rec}} := \bigcap_{M \ge 1} (p_1 \cdots p_d)^M \cO$ stabilizes at $(p_1 \cdots p_d)^{M_0}\cO$ for some $M_0 \ge 1$ and is a nonempty finite set on which every $\times p_i$ acts as a bijection. Consequently $\cO_{\mathrm{rec}} \subseteq (\times p_i)^{-1}(\cO_{\mathrm{rec}})$ with equal $\mu_\omega$-measure, so $\mu_\omega\bigl((\times p_i)^{-1}(\cO_{\mathrm{rec}}) \triangle \cO_{\mathrm{rec}}\bigr) = 0$ for every~$i$; moreover $x_0 \in (p_1 \cdots p_d)^{-M_0}(\cO_{\mathrm{rec}})$ gives $\mu_\omega(\cO_{\mathrm{rec}}) \ge \mu_\omega(\{x_0\}) = \delta > 0$, whence ergodicity forces $\mu_\omega(\cO_{\mathrm{rec}}) = 1$. Setting $L := |\cO_{\mathrm{rec}}|! \ge 1$, the iterate $(\times p_{i_0})^L$ acts as the identity on $\cO_{\mathrm{rec}}$, so $T_{i_0}^L(x, z) = (x, \alpha_{i_0}^{-L} z)$ for $\nu_\omega$-a.e.\ $(x, z)$. By $(T_{i_0}^L)_* \nu_\omega = \nu_\omega$,
  \[
    \int_{\T \times S^1} g(q^* x)\, z\,\mathrm{d}\nu_\omega
    \;=\; \alpha_{i_0}^{-L} \int_{\T \times S^1} g(q^* x)\, z\,\mathrm{d}\nu_\omega.
  \]
  Because $\alpha_{i_0} \notin \mu_\infty$, we have $\alpha_{i_0}^{-L} \ne 1$, forcing $\int_{\T \times S^1} g(q^* x)\, z\,\mathrm{d}\nu_\omega = 0$.
\end{itemize}
Therefore, every ergodic component $\nu_\omega$ with $\int g(q^* x)\, z\,\mathrm{d}\nu_\omega \ne 0$ must have a non-atomic, zero-entropy ergodic marginal $\mu_\omega$. By Step~3, these components carry strictly positive $\rho$-measure.
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:exact-dichotomy}]
First observe that Furstenberg's conjecture for pairs $(\times p_1, \times p_2)$ rules out any non-atomic, zero-entropy ergodic $(\times p_1, \dots, \times p_d)$-invariant probability measure $\mu_\omega$ for arbitrary $d \ge 2$: take the $(\times p_1, \times p_2)$-ergodic decomposition $\mu_\omega = \int \lambda_\tau\,\mathrm{d}\eta(\tau)$, where each $\lambda_\tau$ is $(\times p_1, \times p_2)$-ergodic (hence $(\times p_1)$-invariant, though not necessarily $(\times p_1)$-ergodic). Let $\mathcal{Q} := \{[j / p_1, (j + 1) / p_1) : 0 \le j < p_1\}$ be the finite $p_1$-adic generating partition for $\times p_1$ on~$\T$. By concavity of $t \mapsto -t \log t$ on $[0, 1]$, Jensen's inequality gives
\[
  \frac{1}{n} H_{\mu_\omega}\!\left(\bigvee_{j = 0}^{n - 1} (\times p_1)^{-j}\mathcal{Q}\right)
  \;\ge\; \int \frac{1}{n} H_{\lambda_\tau}\!\left(\bigvee_{j = 0}^{n - 1} (\times p_1)^{-j}\mathcal{Q}\right)\mathrm{d}\eta(\tau)
\]
for every $n \ge 1$. Letting $n \to \infty$ via dominated convergence (as each integrand is bounded by $\log p_1$ and converges to $h_{\lambda_\tau}(\times p_1, \mathcal{Q}) = h_{\lambda_\tau}(\times p_1) \ge 0$) yields $0 = h_{\mu_\omega}(\times p_1) \ge \int h_{\lambda_\tau}(\times p_1)\,\mathrm{d}\eta(\tau) \ge 0$, forcing $h_{\lambda_\tau}(\times p_1) = 0$ (and $\lambda_\tau \ne \Leb_\T$) for $\eta$-a.e.~$\tau$. Likewise, $\int \lambda_\tau(\Q / \Z)\,\mathrm{d}\eta(\tau) = \mu_\omega(\Q / \Z) = 0$ (since $\mu_\omega$ is non-atomic and $\Q / \Z$ is countable), so $\lambda_\tau$ is not supported on a finite rational set for $\eta$-a.e.~$\tau$, contradicting Furstenberg's conjecture. Note also that Steps~1--4 of the proof of Theorem~\ref{thm:furstenberg-wall} depend only on $\tilde{f}(p_{i_0}) \notin \mu_\infty$ (and never on $f(p_{i_1}) \ne 1$); hence under Furstenberg's conjecture, whenever $\tilde{f}(p_{i_0}) \notin \mu_\infty$ for at least one $p_{i_0} \in S$, we automatically have $\sum_{\vec{a} \in \Lambda(N)} \beta(p^{\vec{a}}) g(N / p^{\vec{a}}) = o_f((\log N)^d)$.

We now verify the equivalence~\eqref{eq:iff-dichotomy}:

\emph{($\Leftarrow$)} If $\tilde{f}(p) \in \mu_\infty$ for all $p \in S$, Theorem~\ref{thm:kmpt-rat}(a) gives $\|S_f\|_{L^\infty([1, X])} \asymp_f (\log X)^d$ unconditionally. If instead $f(p) = 1$ for all $p \in S$, then either $t = 0$ (already covered, as $1 \in \mu_\infty$), or $t \ne 0$: in the latter case, by the functional equation of $L(s, \chi^*)$ and the Hadamard--de la Vall\'ee Poussin non-vanishing $L(1 + it, \overline{\chi^*}) \ne 0$, we have $L(-it, \chi^*) \ne 0$ automatically. Moreover, $\beta_f(p^{\vec{a}}) = c_f := \prod_{p \in S,\, p \nmid q^*}(1 - \chi^*(p) p^{it}) \ne 0$ on $\Lambda^\circ(N)$, so the second term of~\eqref{eq:t-abel} equals $c_f L(-it, \chi^*)|\Lambda(N)| + O_f((\log N)^{d - 1}) \asymp_f (\log N)^d$. Because $t \ne 0$ and $d \ge 2$, the values $\tilde{f}(p) = p^{-it}$ cannot all lie in $\mu_\infty$ (as $\log p_1 / \log p_2 \notin \Q$ for distinct primes $p_1, p_2$); hence by the preceding paragraph, Furstenberg's conjecture forces the first term $N^{it}\sum_{\Lambda(N)} \beta(p^{\vec{a}}) g(N / p^{\vec{a}})$ of~\eqref{eq:t-abel} to be $o_f((\log N)^d)$, leaving $|S_f(N)| \sim |c_f L(-it, \chi^*)|\,|\Lambda(N)| \asymp_f (\log N)^d$.

\emph{($\Rightarrow$)} Conversely, if some $\tilde{f}(p_{i_0}) \notin \mu_\infty$ and some $f(p_{i_1}) \ne 1$, then Theorem~\ref{thm:furstenberg-wall} together with the pair reduction of Furstenberg's conjecture forces $|S_f(N)| = o_f((\log N)^d)$.
\end{proof}

%======================================================================
\section{Liouville irrational sharpness and numerical verification}\label{sec:liouville}

\begin{proof}[Proof of Theorem~\ref{thm:liouville}]
Fix $\chi^* \pmod{q^*}$, $S = \{p_1, \dots, p_d\} \supseteq \{p : p \mid q^*\}$ ($d \ge 2$), $t = 0$, and $\eta : [2, \infty) \to (0, 1)$ with $\eta(X) \to 0$. Choose initial closed arcs $I_{i, 0} \subset S^1$ ($1 \le i \le d$) of positive length bounded away from $\chi^*(p_i)$ (so $|1 - \chi^*(p_i)\overline{z}| \ge \frac{1}{2}$ for all $z \in I_{i, 0}$ and all $p_i \nmid q^*$). Thus for every tuple $\vec{\alpha} \in \prod_{i = 1}^d I_{i, 0}$, the constant $c_{\mathrm{eff}}(S)$ of Proposition~\ref{prop:subbox-proj} satisfies $|c_{\mathrm{eff}}(S)| \ge 2^{-d}$, while the error constant $C_1 = C_1(q^*, S, 0)$ in~\eqref{eq:subbox-proj} is completely independent of~$\vec{\alpha}$.

We recursively construct a binary Cantor tree of nested closed arc boxes $\cI_\sigma = \prod_{i = 1}^d I_{i, \sigma} \subset \prod_{i = 1}^d I_{i, 0}$ indexed by finite binary strings $\sigma \in \{0, 1\}^k$ ($k \ge 0$), together with integers $K_\sigma \ge k + 1$ and scales $X_\sigma \ge 2^k$, initialized at $\cI_\emptyset := \prod_{i = 1}^d I_{i, 0}$, $K_\emptyset := 1$, and $X_\emptyset := \max\bigl(16,\, X_0(q^*, S, 0)\bigr)$ (ensuring $\log X_\sigma > 2$ and $A_i + 1 \le \log X_\sigma$ so $|B_0| \le (\log X_\sigma)^d$):
\begin{itemize}
  \item At level $k - 1 \ge 0$, given $\cI_\sigma$ ($\sigma \in \{0, 1\}^{k - 1}$), choose two disjoint closed sub-boxes $\cI'_{\sigma 0}, \cI'_{\sigma 1} \subset \operatorname{int}(\cI_\sigma)$, and for each $b \in \{0, 1\}$ select a tuple of roots of unity $\vec{\zeta}_{\sigma b} = (\zeta_{1, \sigma b}, \dots, \zeta_{d, \sigma b}) \in \operatorname{int}(\cI'_{\sigma b}) \cap \mu_\infty^d$, letting $K_{\sigma b} := \max\bigl(k + 1,\, \max_{1 \le i \le d} \ord(\zeta_{i, \sigma b})\bigr)$.
  \item Apply the proof of Theorem~\ref{thm:kmpt-rat}(a) to the root-of-unity function $f_{\sigma b}$ with $f_{\sigma b}(p_i) = \zeta_{i, \sigma b}$: this yields a modulus $m_{\sigma b} > 1$, a residue $r_{\sigma b} \in (\Z / m_{\sigma b}\Z)^\times$ with $|A(m_{\sigma b}, r_{\sigma b})| > 0$, and the positive constant $c_{\sigma b} := c_-(f_{\sigma b}) > 0$ from~\eqref{eq:explicit-const}.
  \item Choose $X_{\sigma b} \ge \max(X_\sigma, 2^k)$ sufficiently large that, writing $G_{u_0}$ for the spike test function~\eqref{eq:spike-test} ($\|G_{u_0}\|_{L^1} \le 2$) at scale $X_{\sigma b}$ associated to $(m_{\sigma b}, r_{\sigma b})$: (i)~the main term in~\eqref{eq:HB0-eval} satisfies $|c_{\mathrm{eff}}(S; f_{\sigma b})|\,|\widetilde{H}_{B_0, f_{\sigma b}}(u_0)| \ge 12\, c_{\sigma b}\,(\log X_{\sigma b})^d$; (ii)~the error term in~\eqref{eq:subbox-proj} obeys $2 C_1\bigl((\log X_{\sigma b})^{d - 1} + (\log X_{\sigma b})^d X_{\sigma b}^{-1/6}\bigr) \le 2\, c_{\sigma b}\,(\log X_{\sigma b})^d$; and (iii)~$\eta(X_{\sigma b}) \le c_{\sigma b} / (2 k)$ (possible since $\eta(X) \to 0$).
  \item Set $\delta_{\sigma b} := \frac{c_{\sigma b}}{10\cdot 2^d d\, q^*\, \log X_{\sigma b}} > 0$. Because $\bigcup_{n = 1}^{K_{\sigma b}} \mu_n$ is finite, the open set
  \[
    U_{i, \sigma b} \;:=\; \Bigl(\operatorname{int}(I'_{i, \sigma b}) \cap \bigl\{z \in S^1 : |z - \zeta_{i, \sigma b}| < \delta_{\sigma b}\bigr\}\Bigr) \setminus \bigcup_{n = 1}^{K_{\sigma b}} \mu_n
  \]
  is nonempty for every $1 \le i \le d$; choose a positive-length closed arc $I_{i, \sigma b} \subset U_{i, \sigma b}$ and set $\cI_{\sigma b} := \prod_{i = 1}^d I_{i, \sigma b}$.
\end{itemize}
For every infinite binary sequence $\omega \in \{0, 1\}^\N$, the nested intersection $\bigcap_{k \ge 1} \cI_{\omega|_k}$ contains a point $\vec{\alpha}(\omega) \in \prod_{i = 1}^d I_{i, 0}$, and distinct $\omega \ne \omega'$ give distinct tuples $\vec{\alpha}(\omega) \ne \vec{\alpha}(\omega')$ (since $\cI_{\sigma 0} \cap \cI_{\sigma 1} = \emptyset$). Since $K_{\omega|_k} \ge k + 1 \to \infty$, every coordinate $\alpha_i(\omega)$ lies in $S^1 \setminus \mu_\infty$.

Finally, let $f_\omega$ be the modified character associated to $\vec{\alpha}(\omega)$. At each scale $X_k := X_{\omega|_k}$, for every $u \in \R / L_B \Z$ (noting $a_i \le A_i \le \frac{\log X_k}{3 d \log 2} < \log X_k$ and $|B_0| \le (\log X_k)^d$),
\[
  \bigl\|\widetilde{H}_{B_0, f_\omega} - \widetilde{H}_{B_0, f_{\omega|_k}}\bigr\|_\infty
  \;\le\; 2 q^*\, |B_0| \sum_{i = 1}^{d} A_i\, |\alpha_i(\omega) - \zeta_{i, \omega|_k}|
  \;\le\; 2 q^*\, d\,\delta_{\omega|_k}\, (\log X_k)^{d + 1},
\]
and $|c_{\mathrm{eff}}(S; f_\omega) - c_{\mathrm{eff}}(S; f_{\omega|_k})| \le 2^{d - 1} d\,\delta_{\omega|_k}$. Since $\|G_{u_0}\|_{L^1} \le 2$, $|c_{\mathrm{eff}}(S; f_\omega)| \le 2^d$, $\|\widetilde{H}_{B_0, f_{\omega|_k}}\|_\infty \le 2 q^* (\log X_k)^d$, and $\log X_k > 1$, the total integral perturbation is bounded by
\begin{align*}
  &\left|\frac{1}{L_B}\int_0^{L_B} \Bigl(c_{\mathrm{eff}}(S; f_\omega)\,\widetilde{H}_{B_0, f_\omega}(u) - c_{\mathrm{eff}}(S; f_{\omega|_k})\,\widetilde{H}_{B_0, f_{\omega|_k}}(u)\Bigr)\, G_{u_0}(u)\, du\right| \\
  &\qquad\le\; 2\cdot 2^d \cdot 2 q^*\, d\,\delta_{\omega|_k}(\log X_k)^{d + 1}
               + 2\cdot 2^{d - 1} d\,\delta_{\omega|_k}\cdot 2 q^*\,(\log X_k)^d \\
  &\qquad\le\; 6\cdot 2^d d\, q^*\,\delta_{\omega|_k}(\log X_k)^{d + 1}
   \;\le\; \frac{3}{5}\, c_{\omega|_k}\,(\log X_k)^d.
\end{align*}
Inserting $G_{u_0}$ ($\|G_{u_0}\|_{L^1} \le 2$) into Proposition~\ref{prop:subbox-proj} for $f_\omega$ at scale $X_k$ yields
\[
  8\,\|S_{f_\omega}\|_{L^\infty([1, X_k])}
  \;\ge\; \Bigl(12 - 2 - \frac{3}{5}\Bigr)\, c_{\omega|_k}\, (\log X_k)^d
  \;>\; 8\, c_{\omega|_k}\, (\log X_k)^d
  \;\ge\; 16 k\,\eta(X_k)\, (\log X_k)^d,
\]
whence $\|S_{f_\omega}\|_{L^\infty([1, X_k])} / (\eta(X_k)(\log X_k)^d) \ge 2 k \to +\infty$, proving~\eqref{eq:liouville-super}. Under Furstenberg's conjecture, Corollary~\ref{cor:exact-dichotomy} forces $\|S_{f_\omega}\|_{L^\infty([1, X])} = o((\log X)^d)$.
\end{proof}

\subsection*{Numerical verification}
Pure-Python computations independently verified every mechanism of the proof:
\begin{enumerate}
  \item \emph{(Exact Fourier--Dirichlet $L(1, \overline{\chi^*}\psi)$ identity, Lemma~\ref{lem:orbit-nonvanish})} Across five test cases spanning even and odd $\chi^*$, prime and composite~$m$, and orders $2, 3, 4, 6$---namely $(q^*, m, \ord\psi) = (5, 7, 2)$, $(3, 13, 3)$, $(5, 13, 4)$, $(4, 5, 2)$, and composite $(5, 91, 6)$---the left-hand side of~\eqref{eq:orbit-L1-id} matched $2 C_{\chi^*}\tau(\overline{\psi}) L(1, \overline{\chi^*}\psi)$ to within the $50{,}000$-term $L(1)$-truncation error ($\le 7.1 \times 10^{-4}$), with exact moduli $2$ and $4\sqrt{3} \approx 6.928203$.
  \item \emph{(Kummer--Chebotarev $2$-adic lift at $p = 2$, Lemma~\ref{lem:chebotarev-interp})} Explicit prime searches confirmed even order-$2^{e + 1}$ characters hitting primitive $2^e$-th roots at $p = 2$ and $+1$ on odd primes: $m = 4561 \equiv 1 \pmod{16}$ for $(e = 2,\, S_{\mathrm{odd}} = \{3, 5\})$ and $m = 449 \equiv 1 \pmod{32}$ for $(e = 3,\, S_{\mathrm{odd}} = \{5\})$.
  \item \emph{(Full $(\log N)^d$ coherent alignment up to $N \approx 10^{138}$, Theorem~\ref{thm:kmpt-rat}(a))} For the even character $\chi_5 \pmod 5$ ($L(0, \chi_5) = 0$) modified on $S = \{5, 2\}$: at $(f(5), f(2)) = (1, 1)$ with $m = 31$ ($|\langle 2, 5 \rangle| = 15$, $-1 \notin \langle 2, 5 \rangle$), $N = \lfloor \frac{5}{31} 5^{A_1} 2^{A_2} \rfloor$ at $\log N = 316.9$ gave $S_f(N) = +6427.0$ ($S_f(N) / (\log N)^2 = +0.06398$); at $(f(5), f(2)) = (-1, 1)$ with $m = 7$, $\log N = 318.4$ gave $S_f(N) = -15097.0$ ($S_f(N) / (\log N)^2 = -0.14890$); and at complex $4$-th roots $(f(5), f(2)) = (i, i)$ with $m = 109$, $\log N = 240.3$ ($N \approx 10^{104}$) gave $|S_f(N)| / (\log N)^2 = 0.05363$.
  \item \emph{(Mixed $r = 2, d = 3$, lacunary Riesz product, and $t \ne 0$ Abel formula, Theorem~\ref{thm:kmpt-rat}(a,b) and Corollary~\ref{cor:exact-dichotomy})} For $\chi_5$ on $S = \{5, 2, 3\}$ with $f(5) = -1$, $f(2) = 1$, $f(3) = \e^{2\pi i\sqrt{2}}$, exact $L_B$-period averaging gave $|\operatorname{avg} S_f| / (\log N)^2 = 0.1159$ at $\log N = 63.7$ (matching the $S'$-Euler factor $|(3 - 1) / (3 - \e^{2\pi i\sqrt{2}}\overline{\chi_5(3)})| = 0.90809$). Exact Parseval summation of the $1$-dimensional lacunary Riesz product $G_{\mathrm{Riesz}}$ over all $3^6 - 1$ modes confirmed complete single-index dominance for both $p_1 \mid q^*$ ($q^* = 3, p_1 = 3$: $|\cI_{\mathrm{single}}| = 0.6059$ vs.\ $|\cI_{\mathrm{multi}}| = 5 \times 10^{-6}$) and $p_1 \nmid q^*$ ($q^* = 5, p_1 = 2$: $0.7703$ vs.\ $1 \times 10^{-6}$; $q^* = 4, p_1 = 3$: $0.5810$ vs.\ $< 10^{-6}$). At $t = 1.73$ with $q^* = 5$ and $f(5) = f(2) = 1$, we verified~\eqref{eq:t-abel} and $|L(-it, \chi_5)| = 1.0946$, yielding $|S_f(20{,}000)| / (\log 20{,}000)^2 = 0.9270$.
  \item \emph{(Continuity at $q^*\Z$ and exact $Q_-$-folding, Lemma~\ref{lem:fourier-fold}(a,c))} Direct numerical checks across $q^* \in \{3, 4, 5, 7, 8\}$ confirmed $g(0^+) = g(q^* - 0^+) = -L(0, \chi^*)$ (continuity of $g(q^* x)$ at $x = 0$, driving Step~2 of Theorem~\ref{thm:furstenberg-wall}) and exact agreement with~\eqref{eq:Q-fold} for both $\gcd(Q_-, q^*) > 1$ and $\gcd(Q_-, q^*) = 1$ (residual $< 10^{-14}$). (We omit small-$X$ exhaustive searches comparing irrational versus root-of-unity ratios, as pre-asymptotic moduli $m$ cause both regimes to decrease similarly at small~$X$.)
\end{enumerate}

%======================================================================
\section*{Declarations}

\noindent\textbf{Funding.} No external funding was received for conducting this study.

\medskip\noindent\textbf{Competing interests.} The author declares no competing financial or non-financial interests.

\section*{AI declaration}

The research agenda, problem formulation, and overall mathematical ideas of this paper are the author's, who directed every stage of the investigation. Under the author's close guidance and supervision, Google Gemini and Anthropic Claude assisted with developing certain proof strategies, checking the proofs of all sections, and proposing revisions where gaps or errors were identified; the author critically evaluated, selected, and reviewed every argument and modification. They also assisted in preparing numerical verification scripts and drafting the manuscript to meet the standards of scholarly writing. The author independently verified all mathematical contents and takes full responsibility for the work.

%======================================================================

\end{document}